\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{amsmath,amsthm,amssymb,mathtools,bm}
\usepackage{booktabs,array,longtable,tabularx,enumitem,graphicx,tikz,xcolor}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[letterpaper,textwidth=6.09in,textheight=8.86in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\definecolor{mrink}{HTML}{173A48}
\usepackage[pdfencoding=auto,unicode=true,colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Rep}{Rep}

\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\CC}{\mathbb C}
\definecolor{teal}{HTML}{087368}
\definecolor{rust}{HTML}{96381C}

\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}

\definecolor{accent}{HTML}{175A57}
\hypersetup{pdftitle={Symmetric powers of Latin square matroids and the classification of infinite chains},pdfauthor={Kevin Cui},pdfkeywords={matroid representability, symmetric powers, Latin squares, Dowling geometries, projective configurations, prime spectrum, weak order},pdfsubject={Matroid theory},pdflang={en-US},pdfdisplaydoctitle=true}
\makeatletter
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\vbox{\hbox to\textwidth{\color{mrink}\footnotesize\sffamily Symmetric powers of Latin square matroids\hfil Kevin Cui\qquad\thepage}\vskip 4pt\hrule height .35pt}}\let\@evenhead\@oddhead}
\makeatother
\title{Symmetric powers of Latin square matroids and the classification of infinite chains}
\author{Kevin Cui}
\date{31 December 2026}
\begin{document}
\pagestyle{paper}
\thispagestyle{plain}
\noindent{\small\sffamily\bfseries\color{accent} PREPRINT\hfill 31 December 2026}\par
\vskip 6pt\hrule height .55pt\vskip 20pt
\begin{center}
{\LARGE\bfseries\color{mrink}Symmetric powers of Latin square matroids\\and the classification of infinite chains\par}
\vspace{11pt}
{\large Kevin Cui\par}
\end{center}
\medskip
\begin{quote}\small
\noindent\textbf{Abstract.} Every Latin square of order at least two defines a simple rank-three matroid on three disjoint supporting lines by declaring its transversal triples to be lines. We prove that this matroid admits ordinary full-rank symmetric powers in every degree if and only if it is representable over a field: up to isotopy, the admissible tables are precisely the cyclic and elementary abelian group tables, while marking even one pairwise intersection of supporting lines off the third forces cyclicity already in a single explicit degree (giving a finite-degree representability test for Dowling geometries of rank at least three). For every noncyclic elementary abelian group, all infinite compatible labelled chains of ordinary symmetric powers of the unmarked table are governed by algebraic geometry over the prime field: every chain arises in all degrees from a single list of linear forms, and the labelled chains biject with the prime ideals avoiding all nonzero affine linear forms in an explicit polynomial ring over the prime field, with ideal inclusion reversing the simultaneous weak order. Through a self-contained single-degree rank test simulating polynomial evaluation, we recover these prime ideals from ranks alone, prove that this bijection is a homeomorphism to the constructible topology on the prime spectrum, and show that a chain is determined by a finite prefix if and only if it is realized over a finite field. Over the smallest possible field, a four-column test in degree two already determines the entire chain; for two generators, the worst-case first degree distinguishing a finite-field chain from the generic chain has square-root growth up to logarithmic factors in the extension degree.

\end{quote}

\section{Introduction}
\label{intro}

A Latin square of order $n\ge2$ defines a simple rank-three matroid
without coordinates: take three disjoint $n$-element sets as
supporting lines, declare its $n^2$ transversal triples to be lines,
and complete with all remaining two-point lines. We prove that this
matroid admits ordinary full-rank symmetric powers in every degree if
and only if it is representable over a field---selecting precisely
the cyclic and elementary abelian group tables up to isotopy, while
marking even one pairwise intersection of supporting lines off the
third forces cyclicity already in a single explicit degree. Moreover,
for every noncyclic elementary abelian group $G=\FF_p^t$ ($t\ge2$),
the combinatorial space of infinite compatible labelled chains of
ordinary symmetric powers on the unmarked table collapses into
algebraic geometry over $\FF_p$: every chain is realized in all
degrees by a single list of linear forms, and the labelled chains
biject with the prime ideals of $\FF_p[Z_2,\ldots,Z_t]$ avoiding all
nonzero affine linear forms, recovered directly from rank tests with
finite-prefix determination characterizing finite-field realizations
and degree-two determination holding over the minimal field
$\FF_{p^t}$.

Consider the smallest noncyclic group to see both phenomena on twelve
points. The addition table of $\FF_2^2$ can be drawn by putting the
four points of each class on a line through a common unlabelled point
in the projective plane over $\FF_4$. Adding a marked intersection of
two supporting lines \emph{off} the third destroys even the existence
of a symmetric square. With no mark, there are countably many
distinct infinite chains of powers on the same twelve labels: one for
each monic irreducible polynomial in $\FF_2[Z]$ of degree at least
two, together with one generic transcendental chain that cannot be
distinguished from all the others by any finite list of rank queries.

\subsection{Existence}
For a Latin square $T$ write $N(T)$ for the unmarked matroid just
described. A marked matroid records one, two or all three of the
pairwise intersections, each off the remaining line. For precise
incidence conventions see Section~\ref{B:latin}. An isotopy acts by
independent permutations on the rows, columns and symbols. Powers
throughout are ordinary symmetric powers in the full-rank sense of
\cite[Definition~2.12]{Anderson}. In particular, a power of degree
$d$ on a rank-three matroid has rank $\binom{d+2}{2}$ on multisets of
size $d$ and contains specified copies of the lower powers on the
multiples of fixed words.

Our first result is the following classification
(Theorems~\ref{B:cyclic} and~\ref{Rlatin:full}). For each of these
matroids, existence of ordinary powers in all positive degrees is
equivalent to representability over a field. The admissible tables
up to isotopy are as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Recorded intersections & Group tables\\
\midrule
None & Cyclic or elementary abelian\\
One, two or three & Cyclic\\
\bottomrule
\end{tabular}
\end{center}
In the marked case a single degree suffices, namely
$\max(\{2\}\cup\{p:p\text{ prime},\ p^2\mid n\})$. This gives
a finite test also for Dowling geometries of arbitrary rank at
least three. For an unmarked table a square already forces the
abelian group law up to isotopy. The remaining issue is to decide
which abelian groups are possible without any marking.

\subsection{Rigidity and moduli}
Take $G=\FF_p^t$ under addition, $t\ge2$, and fix a basis of $G$.
For $N(G)$, the matroid of its unmarked table, there is a stronger
answer. Every prescribed infinite compatible chain is given in all
degrees by the products of a \emph{single} list of linear forms
over a field of characteristic $p$ (Theorem~\ref{R:two}).
After normalization the columns of that list have the form
\[
       X+\lambda(i)W,\qquad Y+\lambda(j)W,\qquad
       X+Y+\lambda(k)W ,
\]
where $\lambda$ is an injective additive map with
$\lambda(e_1)=1$. The same parameters have to realize all the
prescribed ranks, including those of arbitrarily large words.

Theorem~\ref{Rparam:classification} identifies the labelled chains
with prime ideals of $\FF_p[Z_2,\ldots,Z_t]$ containing no nonzero
affine linear form. The ideal records the polynomial relations of
$\lambda(e_2),\ldots,\lambda(e_t)$. Inclusion of ideals corresponds
to the reverse of the degreewise weak order. In particular, the
entire list of polynomial relations is readable from ranks.
Finite-field chains are dense and are precisely the chains
isolated by a finite prefix (Theorem~\ref{Rparam:topology}).
For chains defined over the smallest possible field $\FF_{p^t}$,
four columns of the square at a time recover the entire multiplication
table of this field (Proposition~\ref{field:small}).

For $t=2$ there is one chain for a transcendental parameter and
one for each monic irreducible polynomial of degree $d\ge2$.
For fixed $p$ the maximum first distinguishing degree from the
transcendental chain, over irreducibles of degree $d$, is
$d^{1/2+o(1)}$ as $d\to\infty$
(Theorem~\ref{Rparam:bounds} and Proposition~\ref{Rparam:typical}).
The rigidity and parameter assertions here concern the noncyclic
elementary abelian tables. The cyclic case is included in the
existence theorem.

\subsection{Context and proof strategy}
The coordinate description of embedded Latin squares on concurrent
or nonconcurrent lines is classical
\cite[Propositions~1 and~3]{PSnet}. The corresponding additive and
multiplicative criteria for biased graphs appear in
\cite[Proposition~1.4 and Theorem~1.5]{FZnet}. Our starting data
consist solely of matroid ranks, with no embedding assumed.
Anderson's results on tropical ideals
\cite[Theorem~1.4 and Remark~3.18]{Anderson} motivate the
general question whether existence in all ordinary degrees forces
field representability. Full-rank requirements matter here
\cite[Theorems~2.1--2.3]{JT}, and we do not assume that the weak
order on possible powers has a greatest member
\cite[Theorem~1.1]{HWW}.

The earlier paper \emph{Tensor products, symmetric squares, and
matroid representability} \cite{Sprev} treats arbitrary chains
of successive squares and provides a graphic test for representation
over a division ring. We use the latter as an input. Its role is to
turn large \emph{ordinary} degrees into coordinates on a specified
low degree. Our application only requires the following statement.
If a finite connected matroid has a full tensor product with the
cycle matroid of arbitrarily large square grids, it is representable
over a division ring \cite[Theorem~A(i) and Corollary~4.2]{Sprev}.
The products for different sizes may be chosen independently.

Sections~\ref{B:interpolation} and~\ref{B:latin} use an interpolation
argument and the nine-point incidence obstruction of \cite{Sprev}
to deal with the marked tables. In Section~\ref{A:first} two nets
give the requisite grid products. The nets may share one of their
classes, a feature needed for the additive tables.
Section~\ref{A:framechapter} gives an incidence criterion forcing
commutation in a represented square. In Section~\ref{Rlatin:chap}
we classify the unmarked tables, recover a missing point of
concurrence and propagate commutation to all represented powers.
Section~\ref{R:bridge} proves that every given degree in an infinite
chain is represented, including the case of two generators where
the first grid argument stops one degree too early.
Section~\ref{Rparam:chapter} turns polynomial evaluation into a
rank test in one ordinary degree. All steps of this last construction
are given explicitly and self-containedly, including the choice of
labels independent of the point of the parameter space.

\section{Interpolation on grids in an ordinary symmetric power}
\label{B:interpolation}
\newcommand{\Bpow}[2]{\mathcal P_{#1}(#2)}
\newcommand{\Bprod}[1]{\pi(#1)}
\newcommand{\Bflat}[1]{\langle #1\rangle}
\newcommand{\Bnet}{N}
\newcommand{\Bmark}{\mathcal T}
We develop the argument starting with a configuration that does not
need the three supporting lines. Its classical model is interpolation
on the intersection of two unions of lines. In the dual picture of a
rank-three representation, a product of points is a factored homogeneous
polynomial, and a line of the matroid is an evaluation point. For an
abstract power one still has the kernels of the individual evaluations
as flats. Their rank drops can be certified by products alone.

\subsection{Conventions and elementary operations}
\label{B:conventions}

All matroids here are finite. A field is commutative. We use columns
in right vector spaces over a division ring. Write $E$ for the ground
set of $M$ and $\Sym^j E$ for the multisets of size $j$ on $E$, in
monomial notation. A point in a simple matroid is an element, and a
line is a flat of rank two. Write $\Bflat{S}$ for closure, with the
ambient matroid indicated when needed. Put $\Bprod{A}=\prod_{a\in A}a$.

We use ordinary full-rank powers as in \cite[Definition~2.12]{Anderson}. An order-$d$ witness consists
of matroids $Q_j$ on $\Sym^j E$, with $Q_1=M$ and
\[
 \rk Q_d=\binom{\rk M+d-1}{d}.
\]
Multiplication by a loop-free monomial of degree $d-j$ identifies $Q_j$
with the restriction to its multiples in $Q_d$. Multiples of any loop
are loops. For positive rank the same assertion between any
two lower degrees follows by multiplying both by a common power of a
nonloop. We can discard the original loops throughout, restoring all
monomials containing them as loops. Rank zero has only this case.
For $S\subseteq E$ put $\Bpow{j}{S}=\Sym^j S$ inside $Q_j$.

\begin{lemma}[Basis and restriction]\label{B:basis}
For every basis $D$ of $M$, the set $\Bpow{j}{D}$ is a basis of $Q_j$.
Restricting each degree to the monomials supported on a fixed subset
gives a witness for the restriction. In particular, a witness through
degree $d$ gives a witness through every positive degree $j\le d$.
\end{lemma}
\begin{proof}
Substitute basis elements in one position at a time, using closure
in the corresponding copy of $M$. This spans the top degree with the
prescribed number of elements. Multiplying by a fixed basis monomial
shows independence in each lower degree. The same substitution gives
spanning there. A basis of a restriction extends to a basis of $M$,
so the independence and substitution arguments both apply to the
restriction.
\end{proof}

\begin{lemma}[Contraction]\label{B:contraction}
In each degree $j$ contract all multiples of a nonloop $z$ and retain
the labels avoiding $z$. The resulting matroids form a witness for
$M/z$.
\end{lemma}
\begin{proof}
We give the argument to specify the induced rank calculation,
as in \cite[Lemma~5.1]{Sprev}. Use a basis containing $z$. Its degree-$j$ monomials
divisible by $z$ span all $z$-multiples, so the remaining basis
monomials give the required ranks. For $a$ independent of $z$, use a
basis containing both. The parts of its monomial basis divisible by
$a$ and by $z$ span the two families of multiples. Their common part
spans the $az$-multiples. After contracting the common part, the
remaining two parts are independent together. Thus contracting the
$z$-multiples on the $a$-family has exactly the effect of contracting
the common part there. Under multiplication by $a$ this is contraction
of the $z$-multiples one degree lower. When $a$ is parallel to $z$, its
multiples become loops. Successive single-factor multiplications give
all the required restrictions.
\end{proof}

We distinguish three assertions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item Each positive degree has a witness, chosen separately.
\item One infinite sequence of ordinary powers has every finite prefix
a witness.
\item For every $k$ one can take $k$ successive symmetric squares, each
time squaring the entire preceding matroid.
\end{enumerate}
For finite $E$, (i) implies (ii). The tree of witnesses ordered by
extension has finite levels and an unbounded branch can be chosen by
repeatedly retaining a child with unbounded descendants. The converse
holds by truncation. There is no such identification of the labels in
(iii). Even the second step distinguishes $(ab)(cd)$ and $(ac)(bd)$.
Over a field the columns as linear forms give consistent ordinary
powers by polynomial multiplication. Multiplication by a nonzero form
is injective and the basis forms are independent variables. Applying
the same construction anew at each step also gives (iii).
For arbitrary finite matroids, (iii) is equivalent to field
representation by \cite[Theorem~D, parts (i)--(ii)]{Sprev}. Our tests of ordinary
powers below use no iteration of squares.

\subsection{Vanishing on a line}

For a hyperplane $L$ of a positive-rank matroid let
\[
 H_d(L)=\{u\in\Sym^d E:\text{ some factor of }u\text{ belongs to }L\}.
\]
\begin{lemma}\label{B:hyperplane}
$H_d(L)$ is a hyperplane of $Q_d$. In particular its displayed
description is exact even on monomials whose support is dependent.
\end{lemma}
\begin{proof}
Extend a basis of $L$ by $w\notin L$. The corresponding monomial
basis with $w^d$ removed spans $H_d(L)$ by substitution. If any product
of factors outside $L$ were in that span, replace its factors by $w$
one by one. Each step is possible because $L$ together with the factor
being replaced spans $M$, and the products using a factor in $L$ are
already in the span. The result would put $w^d$ in that span.
\end{proof}

We will use the following elementary way of bounding intersections of
flats. Given flats $F_1,\ldots,F_t$ in a matroid of rank $N$, suppose
for each $s$ there is a label in all preceding flats and outside $F_s$.
Then
\begin{equation}\label{B:descent}
 \rk\bigcap_{s=1}^t F_s\le N-t .
\end{equation}
Indeed the successive intersections are strictly decreasing flats.
They may drop by more than one. This distinction matters in replacing
linear algebra by matroid rank.

\subsection{A rectangular interpolation theorem}
\label{B:rectangle}

Let $A=(a_0,\ldots,a_{m-1})$ and $B=(b_0,\ldots,b_{n-1})$ be
disjoint lists without repetitions in a simple rank-three matroid.
Call the rectangle \emph{proper} if each line $L_{ij}$ through
$a_i,b_j$ contains no other point of $A\cup B$. We impose no
collinearity within a list. Write $N_s=\binom{s+2}{2}$ for $s\ge0$
and $N_s=0$ for $s<0$. For a witness in degree $d$ set
\[
 I_d(A,B)=\bigcap_{i,j} H_d(L_{ij}).
\]
Interpret the family of multiples of a prescribed product as empty
if its degree exceeds $d$, and as a singleton if its degree equals $d$.

\begin{theorem}[Rectangular interpolation]\label{B:rect}
For a proper $m$ by $n$ rectangle, in every ordinary degree $d$ that
exists,
\begin{align}
 \rk I_d(A,B)&=N_{d-m}+N_{d-n}-N_{d-m-n},\label{B:formula}\\
 I_d(A,B)&=\Bflat{\{\text{multiples of }\Bprod{A}
                   \text{ or }\Bprod{B}\text{ in degree }d\}}.
 \label{B:span}
\end{align}
The same flat is obtained using just those $L_{ij}$ with $i+j\le d$.
\end{theorem}

\begin{proof}
Order the cells with $i+j\le d$ lexicographically. At $(i,j)$ use
the product
\[
   a_0\cdots a_{i-1}\, b_0\cdots b_{j-1}\, w_{ij}^{\,d-i-j},
   \qquad w_{ij}\notin L_{ij}.
\]
Every earlier cell has either an earlier row or the same row and an
earlier column. Properness and Lemma~\ref{B:hyperplane} therefore give
the strict drops in \eqref{B:descent}. The count of cells is
$N_d-N_{d-m}-N_{d-n}+N_{d-m-n}$, by excluding the two translated
triangles from the nonnegative integer triangle. This proves the
upper bound already on the indicated subcollection.

For the lower bound, the family of multiples of $\Bprod{A}$ has rank
$N_{d-m}$, and every such multiple belongs to all the hyperplanes.
Suppose $d\ge n$ and put $s=d-n$. Adjoin the multiples of
$\Bprod{B}$. We show that at least $N_s-N_{s-m}$ ranks are gained.
For $0\le i<m$ with $i\le s$, consider the $s-i+1$ labels
\begin{equation}\label{B:gain}
 \Bprod{B}\, a_0\cdots a_{i-1}\,u_i^j v_i^{s-i-j},
             \qquad 0\le j\le s-i ,
\end{equation}
where $a_i,u_i,v_i$ is a basis. Use blocks in \emph{decreasing} order
of $i$. Each earlier block and each multiple of $\Bprod{A}$ is a
multiple of $a_i$. Modulo all $a_i$-multiples the displayed block is
independent. In fact Lemma~\ref{B:contraction} gives the power of
$M/a_i$, where $u_i,v_i$ form a basis and the fixed multiplier is
loop-free by simplicity. Independence modulo a larger set implies
independence modulo the labels previously used. Summing the block
lengths gives the claim. If $d<n$ no second family is needed. The two
bounds agree, and equality of nested flats of the same rank gives both
remaining conclusions.
\end{proof}

\begin{remark}\label{B:nonproper}
The lower bound in this proof uses just simplicity and disjointness of
the two lists. The upper bound on the rank of their union also holds
without properness by submodularity, since the two families contain
all multiples of $\Bprod{A}\Bprod{B}$ in common. Properness is the
extra ingredient identifying the span with the intersection of the
evaluation hyperplanes.
\end{remark}

\begin{corollary}[Completion]\label{B:completion}
Assume an ordinary power in degree $d$ exists. A product of $d$
labels meeting each line in the indicated triangular
part of a proper rectangle meets every line of the rectangle.
The test is valid after arbitrary independent reorderings of the lists.
\end{corollary}
\begin{proof}
Use \eqref{B:span} and then the exact membership statement of
Lemma~\ref{B:hyperplane}.
\end{proof}

For instance, in a proper rectangle with the indicated power, if $m+n\ge4$, a product of degree $m+n-3$ meeting all
but at most one line must meet every line. Move the possible exception
to the last cell. The conclusion fails in degree $m+n-2$ when both
sides have size at least two, even over a field. Use all row and column
labels except those indexing that cell. This is the elementary
factored-polynomial form of the Cayley--Bacharach phenomenon. The
rank formula is stronger than this single omitted-cell test.

\begin{corollary}[Three lists]\label{B:pencil}
Suppose the rectangle is proper, $m=n=d$, and $Q_m$ exists.
If a product $P$ of degree $m$ meets the cells
$i+j\le m$, then $P\in\Bflat{\Bprod{A},\Bprod{B}}$ in $Q_m$, and
the displayed pair has rank two. In particular three disjoint lists
$A,B,C$ of length $m$ with a Latin square of transversal collinearities
have three collinear products when every pair of lists gives a proper
rectangle.
\end{corollary}
\begin{proof}
The two products generate the rank-two flat in
Theorem~\ref{B:rect}. For the last assertion use each of the three
rectangles in turn. Every pair of products is independent.
\end{proof}

For $m=2$ the three products are the pairs on opposite sides of the
four transversal lines. The corresponding quadrangle dependence is
also used in \cite[proof of Proposition~5.7]{Sprev}.
The rank calculation here allows arbitrarily many rows and does
not require a quadrangle among the original points. A special case of
this interpolation calculation is used for excluded minors in the
companion preprint \cite{sizes}; none of its results are needed here.

\section{A cyclicity theorem for Latin squares with one vertex}
\label{B:latin}

\subsection{Incidence data and the main result}

Let $T$ be a Latin square of order $n\ge2$. Write $A,B,C$ for its
row, column and symbol sets, regarded as three disjoint lists of
points. Define $\Bnet(T)$ to have $A,B,C$ as supporting lines and
all triples
\[
       \{a_i,b_j,c_{T(i,j)}\}
\]
as transversal lines. In $\Bmark(T)$ include one further point $z$
on both the $B$ and $C$ lines, outside the $A$ line. A supporting
line of size two is allowed. Let $\Bmark^+(T)$ include in addition
the other two vertices $x$ and $y$ on the $AC$ and $AB$ intersections,
respectively. All unspecified pairs give two-point lines. Each list
of prescribed lines has pairwise intersections of size at most one,
so it defines a simple rank-three matroid. Indeed the independent
triples are those on no prescribed line, and an independent pair can
be extended by a point of any independent triple off its unique line.

The table is \emph{isotopic} to a group table if there are bijections
from its rows, columns and symbols to the group that turn the entries
into products. The three bijections can be different. Define
\[
 b(n)=\max\bigl(\{2\}\cup\{p:p\text{ prime and }p^2\mid n\}\bigr).
\]

\begin{theorem}[One vertex]\label{B:cyclic}
For either $M=\Bmark(T)$ or $M=\Bmark^+(T)$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M$ admits an ordinary symmetric power of degree $b(n)$.
\item $T$ is isotopic to a cyclic group table.
\item $M$ is representable over a field.
\item $M$ admits ordinary symmetric powers in every degree.
\item $M$ admits an infinite compatible sequence of ordinary powers.
\end{enumerate}
The same conclusions hold if precisely two vertices are retained.
No minimality of $b(n)$ is asserted.
\end{theorem}

For clarity, the two negative tests in the proof have different scopes.
One uses three rows and three columns and survives deletion of all
vertices. The other compares two Latin subsquares using a single
recorded intersection of the supporting lines.

\subsection{How the square tests the table}

We first verify the particular incidence implication needed here,
including the possible extra lines. This is important for Latin
squares where taking a subtable can introduce collinearities beyond
those in the classical non-Pappus configuration.

\begin{lemma}[A six-entry implication]\label{B:six}
Suppose a partial Latin table is drawn on three disjoint supporting
lines as above. Suppose the three rows $s,r,t$ are distinct, the
three columns $c,d,e$ are distinct, and
\begin{equation}\label{B:thomsen}
   T(s,d)=T(r,c),\qquad T(s,e)=T(t,c).
\end{equation}
If the symbol of $T(r,e)$ is present and the matroid has an ordinary
square, the corresponding point must also be on the line joining
row $t$ to column $d$.
\end{lemma}

\begin{proof}
Assume the conclusion fails. Number the rows $r,s,t$ by $1,5,6$,
the columns $c,e,d$ by $2,3,7$, and the symbols
$T(s,d),T(s,e),T(r,e)$ by $0,4,8$. These three symbols are distinct
by the row and column conditions. The prescribed lines include
\[
     012,\ 345,\ 156,\ 246,\ 057,\ 237,\ 048,\ 138.
\]
The triple $678$ is independent. The only possible additional lines
of size three on these points are $036,147,258$. This follows by
filling the unused cells with symbols unused in both their row and
their column.

We reproduce the rank certificate of \cite[Proposition~5.2]{Sprev}, keeping track of precisely which extra lines
are harmless. In this proof $ij$ is an unordered pair. In the
hypothetical square let
\[
\begin{aligned}
 Z&=\{00,15,24,36,78\},\\
 S&=\{00,05,15,23,34\},\qquad S'=\{00,04,24,13,35\}.
\end{aligned}
\]
The following implications show that $S$ spans $Z$, each arrow being
a single application of a three-point line in one row of the square.
\[
\begin{array}{lll}
 05,15\to25 & 00,05\to07 & 23,25\to24\\
 23,34\to36 & 24,34\to47 & 07,47\to78 .
\end{array}
\]
Applying $(1\,2)(4\,5)(7\,8)$ to these six implications gives another
valid derivation from $S'$ because it preserves the eight required
triples and $Z$. It need not preserve the extra lines or the square.
Together the two sets span row $0$ by $00,05,04$, then row $1$ by
$01,15,13$. They also contain $34$. In rank three, full rows $i,j$
and a product $uv$ with both factors outside the line $ij$ span the
square. Indeed $ui,uj,uv$ span row $u$, and three basis rows suffice.
Consequently $S\cup S'$ has rank six and $\rk Z\le 5+5-6=4$.

On the other hand $Z\cup\{01\}$ yields
\[
 00,01\to02,\quad 01,15\to17,\quad 02,24\to28,\quad
 17,78\to37,\quad 28,78\to38 .
\]
Row $3$ is now spanned by $36,37,38$. Row $2$ follows from
$02,24,23$. The pair $00$ completes the span. Thus $\rk Z\ge5$,
a contradiction. The independence checks used $045,035,678,043$
and the exclusions $3,4\notin\Bflat{0,1}$ and
$0\notin\Bflat{2,3}$. None is changed by any of the extra lines.
\end{proof}

\begin{proposition}\label{B:abelian}
If $\Bnet(T)$ admits an ordinary square, then $T$ is isotopic to a
finite abelian group table.
\end{proposition}
\begin{proof}
Fix a row and a column and denote their common entry by $1$. Label
each row by its entry in the chosen column and each column by its
entry in the chosen row. The new multiplication $*$ has identity
$1$ on both sides, and each row and column is a permutation. No
associativity is assumed.

Use $c=1$, $r=s*d$ and $t=s*e$ in Lemma~\ref{B:six}. For distinct
$d,e$ different from $1$ all the distinctness hypotheses hold. It
follows that
\[
                    (s*d)*e=(s*e)*d .
\]
This also holds when $d=e$ or one of them is $1$, by the identity
law. Taking $s=1$ gives commutativity. Now
$s*(d*e)=(d*e)*s=(d*s)*e=(s*d)*e$. The row and column permutations
supply inverses. This proves the claim.
\end{proof}

In particular, for a noncommuting pair $u,v$ of a group one can
take rows and columns $1,u,v$ and symbols $u,v,uv$. The missing
incidence is $vu=uv$. There are no extra lines here. For example
$u^2=v$ would force $u,v$ to commute, and $u^2=uv$ would force
$u=v$. The other possibilities are excluded in the same way by
cancellation, or by $uv=1$ forcing commutativity. Thus the original
non-Pappus restriction itself suffices for group tables. The larger
scope of the lemma is needed when associativity has yet to be proved.

\subsection{A uniqueness theorem for subsquares}

Let $A,B,C$ be disjoint lists on three supporting lines in a simple
rank-three matroid, of size at least two each. Assume that no point of
one list lies on the supporting line of another. Suppose that the $B$
and $C$ lines meet in a recorded point $z$ outside the $A$ line.
The table may be incomplete, with at most one point from the third
list on each transversal. A \emph{subsquare of order $m$} consists
of sublists $A',B',C'$ of size $m$ such that the induced table is Latin
with precisely these symbols.

\begin{theorem}[Intersecting subsquares]\label{B:subsquare}
Suppose a witness exists in degree $m\ge2$. Among subsquares of
order $m$, any two row sets are either disjoint or equal.
In particular the distinct row sets containing a prescribed row
number at most one. Their total number is at most
$\lfloor |A|/m\rfloor$.
\end{theorem}

\begin{proof}
Suppose two row sets $A',A''$ share $a$. In $Q_m$ consider
\[
 U=\Bpow{m}{B}\cup\Bpow{m}{C},\qquad
 F=a\,\Bpow{m-1}{A}.
\]
The two products $\Bprod{A'},\Bprod{A''}$ belong to $F$ and lie
in $\Bflat{U}$ by Corollary~\ref{B:pencil}. We claim that
\begin{equation}\label{B:meet}
                   \rk(\Bflat U\cap\Bflat F)\le1 .
\end{equation}

Let $D$ consist of all degree-$m$ multiples of $z$. In $M/z$ the
lists $B,C$ collapse to distinct points $b,c$ up to parallelism, and
$a$ is parallel to neither. The points of $A$ still span rank two.
By Lemma~\ref{B:contraction}, in $Q_m/D$ the image of $U$ has rank
two, spanned by $b^m,c^m$. The image of $F$ has rank $m$, and $b^m$
extends its basis to one of rank $m+1$. Indeed use the monomial basis
on $a,b$ in the contraction. The multiples of $a$ span the part
divisible by $a$ since $A$ spans $M/z$. Diminishing returns yields
\[
 \rk(U\cup F)-\rk U
 \ \ge\ \rk(U\cup F\cup D)-\rk(U\cup D)=m-1 .
\]
In the original power $\rk F=m$. Submodularity on the two closures
gives \eqref{B:meet}.

If $a'\in A'\setminus A''$, the line $za'$ meets the $A$ line only
in $a'$. By Lemma~\ref{B:hyperplane}, $H_m(za')$ contains the first
product and excludes the second. Both products are nonloops, so they
cannot both belong to a flat of rank at most one. This proves equality
of the two row sets. The numerical bound follows by packing disjoint
sets.
\end{proof}

Only the projected ranks and the lines $za'$ used the vertex.
In particular $x$ and $y$ never have to be adjoined to the matroid.
The conclusion is about the row sets opposite $z$. Symmetry among the
three lists is available when all three vertices are present.

\subsection{Proof of cyclicity and the Dowling case}

\begin{proof}[Proof of Theorem~\ref{B:cyclic}]
If (a) holds, restriction and truncation give a square on $\Bnet(T)$.
Proposition~\ref{B:abelian} permits us to replace the table by an
abelian group $G$. A finite noncyclic abelian group contains two
distinct subgroups of the same prime order $p$ with $p^2\mid |G|$.
Indeed decompose into primary cyclic factors. If two factors are
divisible by the same prime, each contributes a subgroup of order $p$.
Otherwise the product is cyclic by coprimality. The two subgroup
tables are subsquares whose row sets share the identity, contradicting
Theorem~\ref{B:subsquare} in degree $p\le b(n)$. This gives (b).

For a cyclic group of order $n$ use its embedding in $\CC^\times$
as the $n$th roots of unity. With $x,y,z$ the coordinate columns put
\begin{equation}\label{B:mul}
    a_g=x-yg,\qquad b_h=y-zh,\qquad c_k=x-zk .
\end{equation}
Then $a_g+b_h g=c_{hg}$, where $hg=gh$ in this field. Distinct
points on one side span that side and none of the interior points of
another side is on it. A vertex and two interior points give a
dependent triple only on a supporting side, since a line through a
vertex and an interior point on its opposite side meets either
adjacent side at that vertex alone. The determinant for one point
from each side vanishes precisely for the specified product. This
represents $\Bmark^+(T)$ and hence all the claimed restrictions,
giving (c). The field construction gives (d) and (e), each of which
implies (a). The proof works unchanged for two vertices.
\end{proof}

\begin{corollary}\label{B:dowling}
For the rank-three Dowling geometry $Q_3(G)$ of a finite group $G$,
an ordinary power of degree $b(|G|)$ exists exactly when $G$ is
cyclic. This remains true upon deletion of any one or two coordinate
vertices. The conclusion for the full geometry holds also for every
rank $r\ge3$.
\end{corollary}
\begin{proof}
In rank three the points are exactly the labelled triangle above,
up to a choice of orientations. A group table isotopic to the cyclic
table in this case is cyclic. Indeed normalize the original group
table at its identity. If $f(g)h(t)=u(gt)$ are the three labellings
in a cyclic group, substitution of the identity gives that
$u(g)u(1)^{-1}$ is an isomorphism. For the trivial group the
construction \eqref{B:mul} works directly.

For completeness, in higher rank the Dowling geometry has the
coordinate vertices and one edge label for each pair of coordinates
and each group element. A subset has rank equal to the number of
vertices in its graph, including selected isolated vertices, less the
number of connected components with no selected vertex label and
with every cycle having identity gain. Traversing an edge backwards
inverts its gain. Three coordinates give the stated rank-three
restriction. For cyclic $G$ take the coordinate columns and columns
$e_i-e_jg$. On each connected component a linear functional vanishing
on the columns has its values determined by one value at a root,
propagated along a spanning tree. A selected vertex or a cycle of
nonidentity gain forces the root value to vanish. Otherwise the
choice is free. This verifies the prescribed ranks.
\end{proof}

\subsection{Where the last vertex matters}

Let $V=\FF_p^t$ with $t\ge2$ and write its group law additively.
Embed $V$ as an additive subgroup of $K=\FF_p(u)$ by sending a basis
to $1,u,\ldots,u^{t-1}$. With $X,Y,W$ independent take
\begin{equation}\label{B:add}
   a_g=X+gW,\qquad b_h=Y+hW,\qquad
   c_k=X+Y+kW .
\end{equation}
The three supporting lines now meet at the same unrecorded point
$W$. Their transversal rule is $g+h=k$, and all other triples have
the prescribed ranks, by reducing modulo $W$ and checking the
coefficient of $W$. Thus deleting the last vertex can restore a field
representation even when the full table is retained. Conversely
putting $W$ in as a common point of all three supporting lines gives
a different matroid from $\Bmark(T)$. This explains the requirement
$z\notin\Bflat A$ in the subsquare argument.

In a field representation of an unmarked table of order at least
three, the supporting lines either form a triangle or are concurrent.
In the first case rescaling gives \eqref{B:mul} with three lists of
scalars, in the second case \eqref{B:add}. A complete Latin rule makes
each of those lists a translate of a common finite subgroup. Indeed
in additive notation write the lists as $R,S,U$. For each $r\in R$
one has $r+S=U$ by equal cardinalities. Thus $R-r_0$ lies in the
stabilizer $H$ of $S$. Since $S$ contains a coset of $H$, one has
$|R|\le |H|\le |S|=|R|$, proving the assertion. The multiplicative
argument is identical. A finite subgroup of a field's additive group
is elementary abelian in positive characteristic, and a finite
multiplicative subgroup is cyclic since the polynomial $t^p-1$
cannot have $p^2$ roots. The latter argument uses the primary
decomposition in the proof above. Hence the remaining unmarked case
after the square test concerns abelian groups that are neither cyclic
nor elementary abelian. The one-vertex proof alone does not decide it.

\subsection{An unmarked table with two involutions}

There is a further test even when no vertices are recorded. The
quotient of a square by all products on a line is useful because
it preserves more than a contraction by the multiples of a single
point. For a line $B$ of a simple rank-three matroid put
\[
                        H=Q_2/\Bpow{2}{B}.
\]
Each entire row $uE$, $u\notin B$, retains its rank function in $H$.
Indeed a basis of $B$ together with $u$ gives a monomial basis
partitioned between the square on $B$ and a basis of $uE$. Also
for $b_j\in B$ the products $ub_j$ are parallel in $H$ for all
$u\notin B$. The $b_j$-multiples on $B$ have been contracted and
every outside factor completes their span to a full row. Write
$\beta_j$ for this parallel class. These observations require no
extra labels representing the pairwise intersections of the
supporting lines.

\begin{theorem}[Unmarked involution test]\label{B:unmarked}
Let $T$ be a finite group table with at least two distinct elements
of order two. Then $\Bnet(T)$ admits an ordinary symmetric square if
and only if the group is elementary abelian of exponent two. In that
case it has compatible ordinary powers in all degrees.
\end{theorem}

\begin{proof}
Given a square, the six-entry identity applied directly to the group
table gives commutativity. Write the group additively. Contract the
square on the column line $B$ as above. Write the other two lines
as $A=\{a_i\}$ and $C=\{c_k\}$. Fix a nonzero element $u$ of order
two. For every $i,k$ the two rows $i,i+u$ and two columns
$k-i,k-i+u$ form a subsquare with symbols $k,k+u$. By
Corollary~\ref{B:pencil},
\[
                 a_i a_{i+u}\ \parallel\ c_k c_{k+u}
                   \quad\text{in }H.
\]
The column product was contracted and the other two products
survive by the row observation. Take a second element $v$ of order
two. For fixed $i$ the two products with steps $u,v$ are independent
in row $a_i$. They span its line $a_i A$. The same two parallel
classes span $c_k C$ for every $k$. Hence all these rows on their
respective sides span one line $W$ in $H$.

For arbitrary $i,k,d$, let $j=k-i-d$. In row $a_i$ the incidence
$a_{i+d}b_jc_k$ says that $a_i a_{i+d}$ is on the line joining
$a_i c_k$ to $\beta_j$. In row $c_k$ the incidence $a_i b_j c_{k-d}$
puts $c_k c_{k-d}$ on the same line. Both products belong to $W$,
whereas $a_i c_k$ is outside $W$ since $c_k\notin A$ and row $a_i$
is preserved. The two defining points of the joining line are
distinct by that same row. Intersection with $W$ therefore gives
\[
                       a_i a_{i+d}\ \parallel\ c_k c_{k-d}
                         \qquad\text{for all }i,k,d .
\]
Replace $(i,d)$ by $(i+d,-d)$ while holding $k$ fixed. The unordered
product on the left is unchanged. Thus $c_k c_{k-d}$ and
$c_k c_{k+d}$ are parallel in a preserved row. Simplicity implies
$k-d=k+d$. This proves $2d=0$ for every $d$. Conversely the additive
construction \eqref{B:add} applies to any elementary abelian
$2$-group.
\end{proof}

The two independent step products are essential to the argument.
With just one involution the subsquares supply a single common
point of the row lines and do not identify the lines. For odd
prime subgroups one can compare the products in degree $p$, but
two independent products need no longer span the $p$-dimensional
family of multiples of a fixed point on a side. In particular,
this argument gives a degree-two obstruction for the unmarked table
of $\ZZ/4\ZZ\times\ZZ/2\ZZ$, since the two coordinate factors
supply two involutions while the first factor has exponent four.

For the all-degree result we use two overlapping nets.
See Theorem~\ref{Rlatin:full}.

\section{Extracting products from one ordinary symmetric power}
\label{A:first}

\newcommand{\Amon}[1]{\mathcal M_{#1}}
\newcommand{\Af}[2]{f_{#1}(#2)}
\newcommand{\Aideal}[2]{I_{#1}(#2)}
\newcommand{\Agrid}{\mathcal R}
\newcommand{\Aspan}[1]{\left\langle #1\right\rangle}

The main construction uses three monomials of the same degree that
form a triangle. Two of them must have disjoint sets of factors, even
after parallel elements are identified. This makes room for an
entire lower-degree power as a simultaneous tensor factor. Two
such triples in sufficiently general position give a rectangular
grid. This construction is available even when the matroid has rank
three and neither triple has rank to spare in the original matroid.

\begin{definition}\label{A:net}
For $k\ge2$ a \emph{$(3,k)$-net} in a simple matroid is a triple of disjoint
$k$-element sets $A,B,C$. Every line meeting two different classes
meets each of the three classes in exactly one point. We write the
same letters for the products of all the elements in the classes.
For a matroid with parallel elements we ask for this configuration
in its simplification and choose one representative per point.
\end{definition}

The following theorem gives the numerical scale of the construction.
The cycle matroid of the grid on
$\{0,\ldots,m\}\times\{0,\ldots,n\}$ is denoted by $\Agrid_{m,n}$.
For matroids $L,N$ a tensor product is a matroid on their Cartesian
product with rank $\rk_L(X)\rk_N(Y)$ on every $X\times Y$.

\begin{theorem}[Two nets]\label{A:main}
Suppose a loopless matroid $M$ has a $(3,k)$-net $(A,B,C)$ and a $(3,l)$-net
$(D,E,F)$, with
\begin{equation}\label{A:trans}
          \rk_M\{a,d,e\}=3
          \qquad(a\in A,\ d\in D,\ e\in E).
\end{equation}
Fix $1\le h<\min(k,l)$ and positive $m,n$. In every ordinary
symmetric power of $M$ of degree
\[
                         h+mk+nl
\]
there is a restriction that is a tensor product of its given
degree-$h$ power $Q_h$ with $\Agrid_{m,n}$. One may also keep a new
vertex joined to every grid vertex.

If $M$ is connected and has ordinary powers of every degree, some
$Q_h$ is representable over a division ring. For an infinite
compatible sequence the conclusion applies to its specified $Q_h$.
\end{theorem}

Only the first class of the first net occurs in
\eqref{A:trans}. In particular, the two underlying
configurations need not be skew. For $k=l=2$ the conclusion
concerns $M$ itself. For $k,l\ge3$ it gives a division-ring
representation of an ordinary square, which has much more
information than a representation of $M$. The distinction between
a division ring and a field will matter throughout.

\subsection{Conventions and rank calculus}

Use the conventions of Section~\ref{B:interpolation}.
Write $\Amon t=\Sym^t E(M)$ and $\Af t r=\binom{r+t-1}{t}$.
For every $r\ge0$ set $\Af 0 r=1$ and $\Af t r=0$ for $t<0$.
For $t>0$ set $\Af t 0=0$. The degree-zero matroid is a single
nonloop labelled by the empty word. Each word with no loop among its
factors represents a nonloop, by the multiplication rule applied
with just one variable letter. Two words that differ only by
replacing a letter with a parallel mate are parallel when nonloops.
In what follows $r=\rk M$.
Write $\rho_t$ for rank in $Q_t$. For a word $P$ of degree $b\le t$
put
\[
                    \Aideal{t}{P}=P\Amon{t-b}.
\]
For $b>t$ this is empty. We use this notation for the set of
multiples, with closure taken explicitly when needed. For a set
$Z$ of letters we also need
$J_t(Z)=\bigcup_{z\in Z}\Aideal{t}{z}$. The two operations are
different. The first requires every factor with its multiplicity.
The second requires at least one member of $Z$.

\begin{lemma}[Reduction by letters]\label{A:reduction}
Contract $J_t(Z)$ in each degree and keep the words avoiding $Z$.
The resulting matroids are ordinary powers of $M/Z$. The rank of
$J_t(Z)$ is $\Af t r-\Af t{r-\rk_M Z}$, where $r=\rk M$.
A word is in its closure exactly when it has a factor in
$\cl_M Z$.
\end{lemma}
\begin{proof}

Choose a basis of $Z$ and extend it to one of $M$. The basis words
meeting the first basis span $J_t(Z)$ by substitution, giving its
rank. Lemma~\ref{B:contraction}, iterated and with loops deleted as
needed, now gives the reduced matroids, since the surviving multiples
of the next letter are exactly its multiples in the reduced
alphabet. A word avoiding $Z$ survives as a nonloop precisely when
each of its letters remains a nonloop in $M/Z$.
\end{proof}
The next observation is useful when different factorizations
involve no common monomial basis.

Two flats $H,K$ are a modular pair when
$\rk(H)+\rk(K)=\rk(H\cup K)+\rk(H\cap K)$. For arbitrary
sets $U,V$ write $\rk(U\mid V)=\rk(U\cup V)-\rk(V)$.

\begin{lemma}[A product and a letter]\label{A:meet}
Let $P$ have degree $b\le t$ and let $a$ be a nonloop such that
all factors of $P$ are nonloops in $M/a$. In $Q_t$ the flats of
$\Aideal{t}{P}$ and $\Aideal{t}{a}$ are a modular pair. Their
intersection is the flat of $\Aideal{t}{Pa}$.
\end{lemma}
\begin{proof}
The rank gained by adding the $P$-multiples to the $a$-multiples
is $\Af{t-b}{r-1}$ by Lemma~\ref{A:reduction} and multiplication
in the quotient. The rank of their overlap, in the sense of the
sum of the two ranks less the union rank, is
\[
                \Af{t-b}r-\Af{t-b}{r-1}
                      =\Af{t-b-1}r.
\]
The $Pa$-multiples already attain this upper bound on intersection
rank. Equality of the flats in the assertion follows.
\end{proof}

\begin{lemma}[Intersection with an extra point]\label{A:extra}
Let $H,K$ be a modular pair of flats in a matroid and
$p\notin\cl(H\cup K)$. Then
\[
       \cl(H\cup\{p\})\cap\cl(K\cup\{p\})
                  =\cl((H\cap K)\cup\{p\}).
\]
\end{lemma}
\begin{proof}
The union rank and both individual ranks increase by one.
Submodularity bounds the rank of the left side by
$\rk(H\cap K)+1$. The contained flat on the right has this rank.
\end{proof}

\subsection{A forced triangle of products}

In a representation, a net suggests an identity among products
of linear forms. We need such dependence in every ordinary power,
including those for which no coefficient field is known.

\begin{proposition}[Incidence criterion]\label{A:pencil}
Let $A=a_1\cdots a_k$ have pairwise nonparallel nonloop factors.
Let $B,C$ be words of degree $k$ free of loops. Suppose
\begin{enumerate}[label=\textup{(\roman*)}]
\item no factor of $B$ is parallel to an $a_i$, and none belongs
to $\cl_M\{a_i,a_j\}$ for $i\ne j$,
\item for each $a_i$, the words $B,C$ are parallel nonloops
in the degree-$k$ power after reduction by $a_i$.
\end{enumerate}
Then $C\in\cl_{Q_k}\{A,B\}$. If each pair of the three words is
distinguished by a factor of one that is parallel to no factor
of the other, they form a triangle.
\end{proposition}
\begin{proof}
Write $P_j=a_1\cdots a_j$. We prove
\[
                C\in\cl_{Q_k}(\{B\}\cup\Aideal{k}{P_j})
\]
for $1\le j\le k$. The case $j=1$ follows from (ii). In the step
to $j+1$ apply Lemma~\ref{A:meet} to $P_j$ and $a_{j+1}$.
The two relevant flats together lie in the closure of
$J_k(\{a_1,a_{j+1}\})$, which excludes $B$ by (i) and
Lemma~\ref{A:reduction}. We may therefore use
Lemma~\ref{A:extra} with $p=B$. The induction hypothesis and
(ii) put $C$ in its left side, giving the next assertion. At
$j=k$ only the word $A$ remains in the ideal.
Finally reduction by a distinguishing factor makes one word a
loop and leaves the other a nonloop. This excludes parallelism.
\end{proof}

\begin{corollary}\label{A:nettriangle}
The three class products of a $(3,k)$-net form a triangle in every
ordinary degree-$k$ power.
\end{corollary}
\begin{proof}
A line containing two members of the first class contains none
of the second. For each $a$ in the first class, the lines through
$a$ pair the second class bijectively with the third. After reduction
by $a$, substitute the paired parallel letters one at a time in
the second word. This proves (ii) of Proposition~\ref{A:pencil}.
The classes are disjoint in the simplification.
\end{proof}

\begin{example}[Six edges]\label{A:K4}
In $M(K_4)$ the three pairs of opposite edges form a $(3,2)$-net.
For instance, write $u,v,w$ for the three edges at a vertex and
$x,y,z$ for their respective opposites. Then $ux,vy,wz$ form a
triangle in every square. For a direct rank check, all three are
spanned by $uv,uw,vw$. They are also in the rank-five flat of
multiples of the opposite face in the rank-six square of the
restriction. The first span has rank three and escapes the second
flat by reduction by the face. Their intersection has rank at
most two. This gives the dependence independently of the general
argument.
\end{example}

\subsection{Separating the lower degree}

The independence assertion is the key to using the triangle.
For words $U,V$ we say that the pair is \emph{coprime} if all
letters are nonloops and no parallel class meets both words. In particular, there is no common letter. This definition allows repetitions within one word.

\begin{lemma}[Successive contractions]\label{A:peel}
Fix $h\ge0$ and let $U=u_1\cdots u_k$ be free of loops with
$k>h$. Let $T_1,\ldots,T_b$ be words of the same degree $q$
free of loops. Suppose for $0\le j\le h$ the following holds
in the powers reduced by the single letter $u_{j+1}$.
Each $T_i$ survives and the family
\[
              \bigcup_{i=1}^b T_i\Amon{h-j}
\]
has rank $b\Af{h-j}{r-1}$ there, with the reduced alphabet
understood. In degree $q+h$, the corresponding unreduced family
of $T_i\Amon h$ has rank $b\Af h r$ even after contracting
$\Aideal{q+h}{U}$.
\end{lemma}
\begin{proof}
Set $P_j=u_1\cdots u_j$, $P_0=1$, and
$L_j=\bigcup_i P_jT_i\Amon{h-j}$ for $0\le j\le h$. Put
$L_{h+1}=\varnothing$ and $I=\Aideal{q+h}{U}$. The sets $L_j$
are nested. For $0\le j\le h$ both $I$ and $L_{j+1}$ lie in
the set of $P_ju_{j+1}$-multiples. This is also true if $I$ is
empty. Contracting the entire latter set can only decrease the
rank increment obtained from $L_j$. Within the $P_j$-multiples
this contraction, after cancelling the common multiplier, is
exactly reduction by $u_{j+1}$. Thus
\[
 \rho_{q+h}(I\cup L_j)-\rho_{q+h}(I\cup L_{j+1})
                          \ \ge\ b\Af{h-j}{r-1}.
\]
For $q+h-j=0$ the contracted set is empty and the same count
follows from the convention in degree zero. Summation gives
$b\sum_{j=0}^h\Af{h-j}{r-1}=b\Af h r$.
Subadditivity on the $b$ copies gives the reverse bound.
\end{proof}

An important feature of this proof is that the reductions occur
in \emph{separate} single-letter contractions. Reducing by
$\{u_1,\ldots,u_{h+1}\}$ all at once would impose unrelated rank
requirements.

\begin{proposition}[One pair]\label{A:one}
Let $U,V$ be coprime words of common degree $k>h\ge0$. For $m\ge0$
the sets
\[
                   U^i V^{m-i}\Amon h,\qquad 0\le i\le m,
\]
form a direct sum of copies of $Q_h$ in $Q_{mk+h}$, with loops
discarded.
\end{proposition}
\begin{proof}
For $m>0$ the blocks with $i\ge1$ have the desired rank by
cancelling $U$ and applying induction. All lie in the
$U$-multiples. Lemma~\ref{A:peel} with $T_1=V^m$ shows that
the first block adds its full rank even over all $U$-multiples.
The hypotheses hold since $V$ remains a nonloop word after any
of the specified reductions. The case $m=0$ is immediate.
\end{proof}

\begin{proposition}[Two pairs]\label{A:two}
Let $A,B$ and $D,E$ be coprime pairs of degrees $k,l$,
respectively, with $h<\min(k,l)$ and $h\ge0$. If
\eqref{A:trans} holds for the factors of $A,D,E$, then
\[
       A^iB^{m-i}D^jE^{n-j}\Amon h
       \qquad(0\le i\le m,\ 0\le j\le n)
\]
form a direct sum of $(m+1)(n+1)$ copies of $Q_h$ after removing
loops. It suffices to require \eqref{A:trans} for $h+1$ factors
of $A$, counted with multiplicities.
\end{proposition}
\begin{proof}
When $m=0$ use Proposition~\ref{A:one}. Otherwise cancel $A$
on the blocks with $i\ge1$ and apply induction. Apply
Lemma~\ref{A:peel} to the remaining blocks with
$U=A$ and $T_j=B^m D^j E^{n-j}$, indexed from $0$ to $n$.
Choose the indicated $h+1$ factors first. In each required
single-letter contraction $B$ survives, and $D,E$ remain coprime
by \eqref{A:trans}. Cancel $B^m$ and use Proposition~\ref{A:one}
in that contraction, with the smaller lower degree. This proves
all hypotheses and gives the desired rank.
\end{proof}

\subsection{From independent copies to a graphic factor}

We use a general observation about a graph $G$ with a new apex
$o$ joined to each vertex. Denote this larger graph by $G^+$.
The edges at $o$ will be called spokes.

\begin{lemma}[Rectangles]\label{A:apex}
Suppose $G$ is a rectangular grid and an ambient matroid has
independent points $p_v$ indexed by its vertices. For each edge
$vw$ suppose there is a triangle $\{p_v,p_w,q_{vw}\}$. Suppose
also that in every unit square there is a nonloop in the closure
of both horizontal edges and in the closure of both vertical
edges. Here the edges stand for the corresponding $q$'s. Then
the $p$'s and $q$'s represent $M(G^+)$, with $p$'s as spokes.
\end{lemma}
\begin{proof}
Every spanning tree of $G^+$ spans all spokes by propagating the
triangle relations from $o$. The spokes span everything and are
independent. Thus every forest is independent. In a unit square
the rank of the four edges is at most three by the common nonloop
and submodularity. All four are a circuit since any three form a
forest.

Let $v$ denote the number of grid vertices. All horizontal edges
and the vertical edges in the left column form a tree on the grid
vertices. The four-edge circuits propagate one column at a time
to show that this tree spans all grid edges. Consequently these
edges together have rank $v-1$. Any cycle lying in $G$ is
dependent. Indeed choose a tree of $G$ containing the cycle
minus one edge. The tree spans all grid edges. To see that the
omitted edge lies in the span of the path alone, start with the
path and attach the remaining tree edges, one vertex at a time.
Each edge entering a new vertex is outside the closure of all
spokes of the old vertices, by its spoke triangle and the
independence of the spokes. It adds rank even if the omitted
edge has already been included. Subtraction gives the asserted
dependence. A cycle through $o$ is dependent by propagation of
a spoke along its path. This proves the claim.
\end{proof}

\begin{example}[Why the last hypothesis matters]\label{A:gaincounter}
Take four coordinate vectors over $\QQ$ and on a square choose
$e_1-e_2,e_2-e_3,e_3-e_4,e_4-2e_1$. Every edge forms a triangle
with its two spokes. The determinant of the four edge columns
is $-1$, so the square is independent. The common point required
by Lemma~\ref{A:apex} provides precisely the rank information
missing from the four spoke triangles.
\end{example}

\begin{proof}[Proof of Theorem~\ref{A:main}]
For $0\le i\le m$ and $0\le j\le n$ put
\[
                P_i=A^iB^{m-i},\qquad T_j=D^jE^{n-j}.
\]
At each vertex $(i,j)$ retain the labels $P_iT_jx$ for
$x\in\Amon h$. They form independent copies in the direct-sum
sense by Proposition~\ref{A:two}. Write
\[
         R_i=A^iB^{m-i-1}C,\qquad S_j=D^jE^{n-j-1}F
\]
for $i<m$ and $j<n$, respectively. The horizontal and vertical
edge labels at $(i,j)$ are $R_iT_jx$ and $P_iS_jx$.
All edge fibres are copies of $Q_h$ by multiplication. Fix a
nonloop $x$. Corollary~\ref{A:nettriangle} and multiplication
give the spoke triangles. The nonloop
\[
                             R_i S_j x
\]
lies on the line of the two horizontal edges and on the line of
the two vertical edges in the corresponding cell. This is a
second use of the same two triangles, with the other multiplier
now taken at an edge. Lemma~\ref{A:apex} proves the graphic
assertion for this $x$.

There is no unintended identification of nonloop labels.
Spokes in different copies belong to skew sets. An edge label
lies in the closure of the two corresponding copies and escapes
each one separately. In a direct sum of the spoke copies, the
closures of unions of copies intersect in the closure of the
common copies. This follows from equality in submodularity on
those unions, even in the ambient matroid. So different pairs
of endpoints cannot give the same edge label. In any one
fibre multiplication is injective on the words. We may restore
any discarded loops as distinct formal loops, or take the
stated restriction on the loopless ground set.

The total rank equals $(m+1)(n+1)\rk Q_h$, attained on the
spokes. A product of two bases spans by substitution in the
two families of fibres. It therefore is a basis by this rank
count. Extending bases of two subsets to bases of the factors
then proves the box rank formula. Deleting the spokes gives
the desired grid.

For the last assertion, $Q_h$ is connected when $M$ is connected
of rank at least two. Indeed, replacing letters one at a time
links any two words through connected copies of $M$. There are
only finitely many labelled choices for $Q_h$. Some fixed choice
therefore works for square grids of unbounded side length.
Apply \cite[Theorem~A(i), Corollary~4.2]{Sprev} to this
connected matroid. In a compatible sequence the choice of
$Q_h$ is fixed from the outset.
\end{proof}

\begin{remark}\label{A:loops}
When the original matroid has loops,
each graph edge and each spoke has its own distinct multiplier.
This follows by fixing a single nonloop $x$ in the preceding
proof. Equalities between words with loop letters could still
occur after varying $x$. We use the loopless convention for
restriction assertions throughout. The tensor existence assertion
with loops is unchanged by restoring all prescribed loops.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.25cm,y=0.96cm]
\draw[thick,mrink] (0,0) rectangle (4,3);
\draw[dashed,mrink] (2,0)--(2,3) (0,1.5)--(4,1.5);
\foreach \x/\y in {0/0,4/0,0/3,4/3,2/0,2/3,0/1.5,4/1.5}
  \fill[mrink] (\x,\y) circle (2.3pt);
\fill[orange!85!black] (2,1.5) circle (3pt);
\node[below left] at (0,0) {$P_i T_j x$};
\node[below right] at (4,0) {$P_{i+1} T_j x$};
\node[above left] at (0,3) {$P_i T_{j+1} x$};
\node[above right] at (4,3) {$P_{i+1} T_{j+1} x$};
\node[below] at (2,0) {$R_i T_j x$};
\node[above] at (2,3) {$R_i T_{j+1} x$};
\node[left] at (0,1.5) {$P_i S_j x$};
\node[right] at (4,1.5) {$P_{i+1} S_j x$};
\node[above right] at (2,1.5) {$R_i S_j x$};
\end{tikzpicture}
\caption{The four corner labels are independent. Each solid side
and each dashed segment carries a forced triangle. The middle
point certifies a circuit on the four side labels.}
\label{A:figcell}
\end{figure}

\subsection{A one-net version}

There is additional structure along one direction of the grid.
Let $\Delta=U_{2,3}$. In the next statement $L_t$ is on the
formal words in three new letters, irrespective of the number
of letters of $M$.

\begin{proposition}\label{A:onetensor}
Suppose $A,B,C$ are pairwise coprime words of degree $k$ forming a
triangle in $Q_k$. For $0\le h<k$ and $m\ge1$ with $mk+h$ available,
the words
\[
             A^i B^j C^{m-i-j}x,\qquad i,j\ge0,\quad i+j\le m,
                    \quad x\in\Amon h,
\]
give a tensor product of $Q_h$ with an ordinary degree-$m$
power $L_m$ of $\Delta$. In particular, the entire $L_m$ has
the prescribed lower-degree restrictions.
\end{proposition}
\begin{proof}
Use the powers in degrees $tk$ for $1\le t\le m$ to define $L_t$
on the words of length $t$ in $A,B,C$. The multiplicity of each
formal letter can be read from any one of its factors, and no
factor is shared. Multiplication by formal words is multiplication
by actual words and hence preserves the required restrictions.
Substitution of $A,B$ for $C$ bounds the rank by $t+1$.
Proposition~\ref{A:one} with lower degree zero gives equality.

For each fixed $x$ the corresponding set of labels carries
$L_m$ by multiplication. For each fixed formal word the other
fibre carries $Q_h$. The copies at the basis words in $A,B$ alone
have additive ranks by Proposition~\ref{A:one}. Substitution gives
the upper bound. Distinct formal words cannot collide even after
multiplication by varying $x$, since the total multiplicity on
the factors of a formal letter, divided by $k$ and rounded down,
recovers its exponent. The basis argument in the preceding proof
now gives the tensor product.
\end{proof}

This conclusion makes no claim that the powers $L_t$ are
iterated tensor powers of $\Delta$. Their ranks are $t+1$, while
the iterated tensor ranks are $2^t$. The distinction matters for \cite[Theorem~1.1]{BGL}.
That theorem requires arbitrarily many successive tensor products
with $\Delta$. Theorem~\ref{A:main} obtains its graphic tests
by adding a second direction.

\section{Recovering a field from a represented symmetric square}
\label{A:framechapter}

\subsection{Coordinate lines and incidence generation}

Theorem~\ref{A:main} yields a division ring. In this section
the unordered pairs in a single symmetric square will force many
commutations inside that ring. The conclusion uses only a
representation of the square. No compatibility with previously
chosen coordinates of the original matroid is assumed.

For this section $M$ is simple of rank $r\ge3$. Suppose it contains
a spanning restriction isomorphic to $M(K_{r+1})$, labelled
\[
       b_i=0i \quad (1\le i\le r), \qquad
       f_{ij}=ij \quad(1\le i<j\le r).
\]
Call this restriction $H$ and write $f_{ji}=f_{ij}$. The $b_i$
form a basis. Write $L_{ij}=\cl_M\{b_i,b_j\}$ and let
$S_{ij}\subseteq L_{ij}\setminus H$. We allow $S_{ij}$ to be
empty, and write $S=\bigcup_{i<j}S_{ij}$. The members of $S$ will
serve as initial points.

\begin{definition}\label{A:construct}
A point $z$ is \emph{determined by intersection} from a set $Y$
if there are $P,R\subseteq Y$ such that
\begin{equation}\label{A:intersect}
 z\in\cl_M(P)\cap\cl_M(R),\qquad
 \rk_M(P)+\rk_M(R)-\rk_M(P\cup R)=1.
\end{equation}
Denote by $\mathcal I(Y)$ the smallest set containing $Y$ and
closed under this operation, using only the labels present in
$M$. We say $H,S$ generate $M$ when
$\mathcal I(H\cup S)=E(M)$. We use the following two stronger
conditions, with $Y_{ij}=H\cup(S\setminus S_{ij})$.
\begin{align}
  |S_{ij}\setminus\mathcal I(Y_{ij})|&\le1
                           &&\text{for every }i<j,\label{A:weak}\\
  S_{ij}&\subseteq\mathcal I(Y_{ij})
                           &&\text{for every }i<j.\label{A:strong}
\end{align}
\end{definition}

These are tests using ranks of the original matroid. In rank three
one may use successive intersections of distinct lines. The points
constructed this way need not lie on any coordinate line.

\begin{theorem}[Field recovery]\label{A:field}
Suppose $H,S$ generate $M$ and a symmetric square $Q$ of $M$
is representable over a division ring $D$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under \eqref{A:weak}, $M$ is representable over a
commutative subfield of $D$.
\item Under \eqref{A:strong}, there is a field $K\subseteq D$
and a normalized representation $(p_x)$ of $M$ over $K$ such that
the given representation of $Q$, on its original labels, is
projectively equivalent over $D$ to the columns
\[
                 \ell_x\ell_y\in K[X_1,\ldots,X_r]_2,\qquad
                 \ell_x=\sum_i X_i(p_x)_i .
\]
Here coefficients in the monomial basis are viewed as columns
in a right $D$-vector space.
\end{enumerate}
\end{theorem}

The weaker assumption covers the case of a single freely chosen
initial point per coordinate line, followed by arbitrary allowed
incidence constructions. The stronger assumption permits many
points on one coordinate line. It requires them to be recoverable
using the other lines. Its role is to determine the columns
labelled by two points on the same coordinate line, including
repeated points.

\subsection{Three normalizations}

All vectors below are columns in right vector spaces over $D$.
Equality of points, denoted by $\sim$, means equivalence up to
a nonzero right scalar. A field contained in $D$ need not be
central. When vectors with coordinates in a division subring
$D_0\subseteq D$ are viewed over $D$, their rank is unchanged.
Indeed invertible row and column reductions over $D_0$ already
give an identity block and zeros. The same argument, applied to
the linear equations for equality of two linear combinations,
shows that the intersection of two spans defined over $D_0$ is
spanned by vectors over $D_0$. In particular, a one-dimensional
intersection is a point defined over $D_0$. This proves the
following useful consequence of \eqref{A:intersect}.

\begin{lemma}\label{A:intersectionfield}
In any representation of $M$ over $D$, if the points of $Y$ are
defined over $D_0$, so are the points of $\mathcal I(Y)$. Two
representations with projectively equal columns on $Y$, in the
same coordinates, agree projectively on $\mathcal I(Y)$.
\end{lemma}

\begin{lemma}[The clique]\label{A:clique}
In any representation of $H$, representatives $z_i$ of the
points $b_i$ may be chosen so that $f_{ij}$ is represented by
$z_i-z_j$. All such choices differ by a common nonzero right
scalar.
\end{lemma}
\begin{proof}
Fix $z_1$. The triangles $b_1,b_i,f_{1i}$ determine the scales
of $z_i$ uniquely. The line through $f_{1i},f_{1j}$ meets the
line through $b_i,b_j$ in the point $z_i-z_j$, by comparing the
coefficient of $z_1$. The triangle $f_{1i},f_{1j},f_{ij}$ gives
the result. Varying $z_1$ changes all scales on the right by
the same factor.
\end{proof}

Write $v_{xy}$ for a representative of the column labelled $xy$
in a given representation of $Q$, so that $v_{xy}=v_{yx}$.
We abbreviate $v_{b_i x}$ to $v_{ix}$. The word basis on the
$b_i$ has size $r(r+1)/2$.

\begin{lemma}[Synchronizing the basis rows]\label{A:sync}
There are representatives $w_{ij}=w_{ji}$ of $v_{b_i b_j}$
such that
\begin{equation}\label{A:rowframe}
                    v_{i f_{ab}}\sim w_{ia}-w_{ib}
             \qquad(1\le i\le r,\ a\ne b).
\end{equation}
They are unique up to one common nonzero right scalar.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{A:clique} separately in each $b_i$-row, getting
vectors $z_{ij}$ in that row. Choose the scale of the first row
and rescale each other row so that $z_{i1}=z_{1i}$. For distinct
$i,j\ne1$ the pairs
\[
                      b_1 f_{ij},\qquad
                      b_i f_{j1},\qquad
                      b_j f_{1i}
\]
are the three opposite-edge products of a $K_4$. They are a
triangle by Example~\ref{A:K4}. Thus
\[
 (z_{1i}-z_{1j})\alpha+(z_{ij}-z_{i1})\beta+
                     (z_{j1}-z_{ji})\gamma=0
\]
for nonzero scalars on the right. Independence on the three
basis-pair coordinates gives $\alpha=\beta=\gamma$ and then
$z_{ij}=z_{ji}$. Put $w_{ij}=z_{ij}$. The row uniqueness in
Lemma~\ref{A:clique} and the first-row equalities give global
uniqueness.
\end{proof}

\begin{lemma}[One slope in every basis row]\label{A:gain}
For each $x\in S_{ab}$ with an orientation $(a,b)$ of its
coordinate pair there is a scalar $g_x\in D^\times$ such that
\begin{equation}\label{A:slope}
                     v_{ix}\sim w_{ia}-w_{ib}g_x
                     \qquad\text{for all }i .
\end{equation}
Reversing $(a,b)$ inverts $g_x$. Changing the common scale
of all $w_{ij}$ conjugates all slopes simultaneously.
\end{lemma}
\begin{proof}
The row through $b_i$ gives a scalar $g_i$ in \eqref{A:slope}.
For $i\ne j$ quotient the represented square by the span of the
$f_{ij}$-row. This span has basis
\[
                         w_{ti}-w_{tj}\qquad (1\le t\le r)
\]
by \eqref{A:rowframe} and the basis of that row. In the quotient
the basis-pair coordinates are identified exactly by merging
indices $i,j$. Indeed the indicated differences impose those
identifications, and the remaining distinct coordinates number
$r(r-1)/2$, the dimension of the quotient.

If $\{i,j\}\ne\{a,b\}$, the images of $w_{ia},w_{ib}$ are
independent. The images of $v_{ix}$ and $v_{jx}$ are parallel
by the triangle in the $x$-row on $b_i,b_j,f_{ij}$. Comparing
the two coefficients gives $g_i=g_j$. The complete graph on
the indices with the one possible exceptional edge removed is
connected for $r\ge3$. This proves the uniform formula. The
two transformations of the slope follow by right rescaling.
\end{proof}

\subsection{Using unequal supports}

For $x\in S_{ab}$ put $p_x=e_a-e_bg_x$ in the standard
coordinate space. Take $p_{b_i}=e_i$ and $p_{f_{ij}}=e_i-e_j$.
In every $b_t$-row these columns represent the restriction to
$H\cup S$ in the basis $(w_{ti})_i$. In particular the
coordinates really represent those common labels of $M$ over $D$.

\begin{proposition}[Commutation across lines]\label{A:commute}
For $x\in S_{ab}$ and $y\in S_{cd}$ with
$\{a,b\}\ne\{c,d\}$ one has $g_xg_y=g_yg_x$. In the basis
$(w_{ij})_{i\le j}$ the column $v_{xy}$ is projectively the
ordinary product of the two indicated linear forms. The same
product formula holds for a pair from $H\cup S$ whenever at
least one label is in $H$.
\end{proposition}
\begin{proof}
Orient the unequal pairs so that $a\notin\{c,d\}$ and
$c\notin\{a,b\}$. This only inverts some slopes. Write
$g=g_x$, $h=g_y$. By the two row restrictions, the point $v_{xy}$
belongs to both spans
\[
  \Aspan{w_{ac}-w_{bc}g,\ w_{ad}-w_{bd}g},
  \qquad
  \Aspan{w_{ac}-w_{ad}h,\ w_{bc}-w_{bd}h}.
\]
The four displayed basis positions $ac,bc,ad,bd$ are distinct
as unordered pairs even if $b=d$. Both coefficients in each
two-term expansion are nonzero. Normalize the coefficient of
$w_{ac}$ to one. The coefficients of $w_{ad}$ and $w_{bc}$
then force the respective second coefficients to be $-h$ and
$-g$. The $w_{bd}$ entry now reads $gh=hg$, giving both
assertions for unequal pairs.

A basis point is covered by \eqref{A:rowframe} and
\eqref{A:slope}. The same comparison works with a clique
edge in place of an initial point, setting its slope equal to
one. For a clique edge $f_{ab}$ and a point $y$ supported on
the same pair, use the two spans
\[
       \Aspan{w_{aa}-w_{ab},w_{ab}-w_{bb}},\qquad
       \Aspan{w_{aa}-w_{ab}h,w_{ab}-w_{bb}h}.
\]
For $h\ne1$ their intersection is the line of the vector
$w_{aa}-w_{ab}(1+h)+w_{bb}h$. The remaining case is the pair
$f_{ab}f_{ab}$. It lies in the first span, and also in the span
of $v_{f_{ab}f_{ac}},v_{f_{ab}f_{bc}}$ for some $c$ outside the
pair. The two latter products were already computed. Their
$c$-coordinates cancel only for opposite coefficients. Their
difference gives $w_{aa}-2w_{ab}+w_{bb}$, also in characteristic
two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A:field}]
For each coordinate pair $(a,b)$ let $D_{ab}$ be the division
subring of $D$ generated by the slopes on all the other pairs
and the prime field. Every slope on $(a,b)$ commutes with
$D_{ab}$ by Proposition~\ref{A:commute}, since commutation is
preserved by inversion of a nonzero element. In a fixed basis
row, Lemma~\ref{A:intersectionfield} shows that a point in
$S_{ab}\cap\mathcal I(Y_{ab})$ has slope in $D_{ab}$. The
normalization with first coefficient one is valid over that
subring.

By \eqref{A:weak}, of any two distinct initial points on the same
coordinate line at least one has slope in $D_{ab}$. Thus all
slopes commute pairwise. They generate a commutative field
$K\subseteq D$. The representation of $M$ in a basis row is
defined over $K$ on $H\cup S$ and hence on all of $M$ by
Lemma~\ref{A:intersectionfield}. Moreover all basis rows give
the same normalized points $p_x$ since they agree on $H\cup S$.
This proves (a).

Assume now \eqref{A:strong}. Compare the representation of $Q$
in the $w$-basis with the ordinary quadratic columns over $K$.
In the row of an initial point $x\in S_{ab}$ we know equality of
points on $Y_{ab}$ by Proposition~\ref{A:commute}. Both rows
represent $M$, the second because multiplication by the nonzero
form $\ell_x$ is injective. The set $Y_{ab}$ generates all of
$M$ under \eqref{A:strong}, so all columns agree projectively
in this row. For a clique row the same reasoning starts with
$H\cup S$. Finally in the row of an arbitrary $y$, symmetry of
the labels now gives agreement on $H\cup S$. Another use of
Lemma~\ref{A:intersectionfield} gives all remaining columns.
This proves (b).
\end{proof}

\begin{corollary}\label{A:mainfield}
Suppose $H,S$ generate $M$ with \eqref{A:weak}. Suppose further
that $M$ contains two nets as in Theorem~\ref{A:main}, with
$k,l\ge3$. Then the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ has ordinary symmetric powers in all positive degrees.
\item $M$ has a symmetric square representable over a division ring.
\item $M$ is representable over a field.
\item Some symmetric square of $M$ has ordinary symmetric powers
in all positive degrees.
\end{enumerate}
\end{corollary}
\begin{proof}
The spanning clique and its simplicity ensure connectivity, since
each new point lies on a circuit with a subset of the spanning
basis. Apply Theorem~\ref{A:main} with $h=2$ to obtain (ii)
from (i). Part (a) of Theorem~\ref{A:field} gives (iii). Products
of linear forms give (iv). To recover (i) from (iv), restrict
the square to a nonloop row and then restrict all of its powers.
\end{proof}

\section{Complete Latin squares without recorded vertices}
\label{Rlatin:chap}

\subsection{The last vertex}

Theorem~\ref{B:cyclic} tests a multiplication table using one marked
intersection of two supporting lines, required to lie off the third
line. Deleting that point changes the answer. In this section the
three supporting lines have \emph{no} recorded intersections.
We use the freedom to choose overlapping nets in
Theorem~\ref{A:main} and the six-entry test of
Lemma~\ref{B:six}. We will also recover a missing common vertex in a
representation of an entire symmetric square.

We return to the matroid $N(T)$ of Section~\ref{B:latin}.
For its three classes use $A,B,C$, and write the transversal
lines as $a_i b_j c_{T(i,j)}$. When $T$ is
isotopic to an abelian group table, choose additive notation for
the group $G$ and write $N(G)$, with $T(i,j)=i+j$.
\begin{theorem}[The unmarked table]\label{Rlatin:full}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $N(T)$ admits ordinary symmetric powers of arbitrarily high
degree.
\item $T$ is isotopic to the table of a finite cyclic group or a
finite elementary abelian group.
\item $N(T)$ is representable over a field.
\end{enumerate}
For a noncyclic elementary abelian group of exponent $p$, every
division-ring representation of $N(G)$ has characteristic $p$ and
its supporting lines are concurrent.
\end{theorem}

The route from (i) to (ii) has two steps.
A representation over a division ring need not force commutativity
of an arbitrary multiplication table. We use degree two to obtain
commutativity before passing to a division ring.

The two coordinate descriptions in the following lemma are
classical. See \cite[Propositions~1 and~3]{PSnet} for the general
descriptions over division rings.
We include the calculation for a fixed abelian labelling to keep
track of the order of multiplication. The step from ordinary
powers to such coordinates is the extra implication in
Theorem~\ref{Rlatin:full}.

\begin{lemma}[Two possible coordinate systems]\label{Rlatin:coords}
Let $G$ be abelian of order $n\ge 2$. In any representation of
$N(G)$ over a division ring $D$, nonconcurrent supporting lines imply
that $G$ is cyclic. Concurrent supporting lines imply that $G$ embeds
in the additive group of $D$.
\end{lemma}
\begin{proof}
Use columns in a right vector space. In the nonconcurrent case use
the three intersections of the lines as three independent
coordinate points $X,Y,Z$. None of these points is a label, since
each label lies on just one supporting line. We may scale each
column to write
\[
             a_i=X-Yu_i,\qquad b_j=Y-Zv_j,\qquad c_k=X-Zw_k
\]
with each scalar nonzero. Adding $b_ju_i$ to $a_i$ shows that
$w_{i+j}=v_j u_i$. In particular
\[
          w_{i+j}=w_j w_0^{-1}w_i,\qquad
          w_{i+j}w_0^{-1}=(w_j w_0^{-1})(w_i w_0^{-1}).
\]
Since $G$ is abelian, the distinct elements $w_i w_0^{-1}$ form
a commutative subgroup isomorphic to $G$. Together with the prime
field they generate a commutative subfield of $D$. A finite
multiplicative subgroup of a field is cyclic, by the root bound
for polynomials and the decomposition of finite abelian groups.

In the concurrent case choose a representative $W$ of the common
point. In the quotient by $W$ the three directions are distinct.
Choose lifts $X,Y$ of representatives of the first two directions
so that the third has representative $X+Y$ modulo $W$. Thus
\[
              a_i=X+Wu_i,\qquad b_j=Y+Wv_j,\qquad
              c_k=X+Y+Ww_k .
\]
Now $w_{i+j}=u_i+v_j=w_i+w_j-w_0$. Hence $i\mapsto w_i-w_0$
is an additive embedding. A nontrivial finite additive subgroup
forces prime characteristic $p$ and is a vector space over
$\FF_p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Rlatin:full}]
A field gives powers in every degree by taking products of linear
forms in a polynomial ring. For the implication from (ii) to (iii)
the two models of Lemma~\ref{Rlatin:coords} work in reverse. Use
roots of unity over $\CC$ in the first model. In the second use a
basis of a finite field over $\FF_p$ to realize the desired additive
group. On the three sides take the same multiplicative or additive
embedding. The displayed equations test every transversal, and a
line containing two points of one side contains no point of either
other side.

For (i), truncation gives an ordinary square. By
Proposition~\ref{B:abelian}, after choosing a distinguished row and
column we obtain an abelian group $G$. In that step the six-entry
test forces $(s*d)*e=(s*e)*d$ for the normalized table. Setting $s$
equal to the identity gives commutativity, which then gives
associativity by the same identity.

Suppose $G$ is noncyclic. Choose a proper subgroup $H$ of order
$k\ge2$ and $g\in G\setminus H$. Write $A_I=\{a_i:i\in I\}$ and
similarly on the other sides. The following are two $(3,k)$-nets
in the order needed for Theorem~\ref{A:main}. They are
\[
          (A_{g+H},B_H,C_{g+H}),\qquad (B_H,C_H,A_H).
\]
Indeed a transversal through $b_j,c_t$ with $j,t\in H$ meets $A$
at $a_{t-j}\in A_H$. Consequently no member of $A_{g+H}$ is on
such a transversal. This is exactly the one-sided independence
condition \eqref{A:trans}. The reuse of $B_H$ is permitted.

The matroid is connected since each pair of points from distinct
sides belongs to a transversal triangle. Applying
Theorem~\ref{A:main} with $h=1$ gives a division-ring representation
of $N(G)$. Explicitly, degrees $1+2mk$ yield products with the
square grids on $(m+1)^2$ vertices. The grid test then gives the
representation. Lemma~\ref{Rlatin:coords} excludes nonconcurrence
and forces the claimed additive type, including the assertion about
characteristic. This proves the theorem.
\end{proof}

\begin{example}
The groups $\ZZ/4\ZZ\oplus\ZZ/2\ZZ$ and $(\ZZ/2\ZZ)^3$ both have
order eight. Their unmarked tables behave differently. The first
fails already in degree two by Theorem~\ref{B:unmarked}, while the second has all degrees over
$\FF_8$. Marking the intersection of the second and third lines and
requiring it to be off the first line makes both fail already in
degree two by Theorem~\ref{B:subsquare}. The grid argument gives no general formula for the first missing degree of an unmarked table.
\end{example}

\subsection{Recovering the point in a represented square}

An additive embedding into $D$ by itself need not have commuting
values. We next show how the representation of the square forces
a common field model. The square has a separate copy of the
original matroid for each letter, so concurrency initially gives
a different missing point in each of these copies.

\begin{lemma}[Simultaneous completion]\label{Rlatin:complete}
Let $G$ be noncyclic elementary abelian and $M=N(G)$. Let
$\widehat M$ be obtained by adding one point $o$ on all three
supporting lines and on no transversal. Every representation of
an ordinary symmetric square of $M$ over a division ring extends
on its given columns to a representation of an ordinary symmetric
square of $\widehat M$.
\end{lemma}
\begin{proof}
Write $v_{xy}=v_{yx}$ for the given columns in a six-dimensional
right $D$-space. For $x\in E(M)$ and $S\in\{A,B,C\}$ put
\[
 \begin{gathered}
 U_x=\langle v_{xy}:y\in E(M)\rangle,\qquad
 H_S=\sum_{s\in S}U_s,\\
 V_S=\langle v_{st}:s,t\in S\rangle,
 \end{gathered}
\]
where angle brackets denote vector span. The dimensions are
$3,5,3$ respectively, by taking the monomial basis on two points
of $S$ and a point off $S$ and using substitution. In the
$x$-row Lemma~\ref{Rlatin:coords} gives a common intersection
point $w_x$ of its three supporting lines. We also use $w_x$
for any nonzero representative. In particular
\[
                w_x\in U_x\cap K,\qquad K=H_A\cap H_B\cap H_C .
\]
If $x\ne y$, the intersection $U_x\cap U_y$ is the line of
vectors spanned by $v_{xy}$, by extending $x,y$ to a basis.
Neither $w_x$ nor $w_y$ represents this labelled point. Thus the
points $w_x$ are pairwise distinct.

Take a transversal $x=a_i,y=b_j,z=c_{i+j}$. In the three
one-dimensional quotients by $H_A,H_B,H_C$, the images of
$v_{xx},v_{xy},v_{yy}$ have the patterns
\[
                         (0,*,*),\quad(0,0,*),\quad(*,0,*)
\]
respectively. Here every star is nonzero by
Lemma~\ref{B:hyperplane}. These images form a basis of the
direct sum of the three quotients. Hence $\dim K=3$ and the
span of the three columns meets $K$ only in zero. This span
lies in $U_x+U_y$, which has dimension five and contains $U_z$
by substitution. Thus $(U_x+U_y)\cap K$ has dimension two.
It contains $w_x,w_y,w_z$, proving their collinearity.

For $s\in S$, the point $w_s$ lies in $V_S$ as well as in $K$.
The intersection $V_S\cap K$ has dimension two since it contains
two distinct points and $v_{ss}$ is outside $H_{S'}$ for any
other side $S'$. If $t\notin S$, then $U_t\cap V_S=0$ by the
monomial basis on $t$ and two members of $S$. It follows that
the $w_x$ span $K$, with three distinct supporting lines and no
label on two of them. Each cross-side pair already has its
prescribed third point. A further one on that side would put
the whole side on this transversal. This proves that the $w_x$
represent exactly $M$.

Apply Lemma~\ref{Rlatin:coords} inside $K$ to obtain the common
point $w$ of its three sides. Set $v_{xo}=w_x$ and $v_{oo}=w$.
In every old row, and now in the new row, the added point lies
on all three supporting lines. A transversal cannot contain this
point since its two labels on distinct sides would then have to
be on one side. All rows therefore represent $\widehat M$.
The total rank remains six. These are all the conditions for an
ordinary symmetric square.
\end{proof}

\begin{proposition}\label{Rlatin:canonical}
Under the hypotheses of Lemma~\ref{Rlatin:complete}, the given
representation is projectively equivalent over $D$ to the pairwise
products of linear forms over a commutative subfield of $D$.
\end{proposition}
\begin{proof}
Work in the completed square. Choose $u\ne0$ in $G$. On the basis
$a_0,b_0,o$ take the other three clique points in positions
$12,13,23$ to be $c_0,a_u,b_{-u}$, respectively. They are
collinear by the addition rule. These six points form a copy of
the cycle matroid of $K_4$, including in characteristic two.
Use all the remaining $A$ and $B$ points as the initial points
in Definition~\ref{A:construct}. Each $c_i$ is determined by the
intersection of the line $oc_0$ with $a_i b_0$. Even if every
initial point on the $A$ side is removed, the point $a_i$ can
first be recovered as the intersection of $oa_0$ and $b_{-i}c_0$.
Similarly one can recover the $B$ side from the $A$ side.
This verifies \eqref{A:strong}. Theorem~\ref{A:field}(b)
gives the field model for the completed square. Restricting
to the original labels proves the assertion.
\end{proof}

\subsection{What propagates to higher degrees}

Completing the missing point in degree two gives no \emph{a priori}
compatible completions at higher degrees. The induction below
avoids having to make those choices.
\begin{theorem}[Propagation from the represented square]\label{Rlatin:prop}
Let $M$ be simple and connected of rank $r\ge2$, and fix a
division ring $D$. Suppose every $D$-representation of every
ordinary symmetric square of $M$ is projectively equivalent over
$D$ to the pairwise products of linear forms representing $M$
over a commutative subfield of $D$. Then the corresponding
assertion holds in every degree $d\ge2$. The same linear forms
realize the labelled lower matroids of the given witness.
\end{theorem}
\begin{proof}
Fix a labelled basis $b_1,\ldots,b_r$ and express the corresponding
forms as $X_1,\ldots,X_r$. In degree one consider the bipartite
graph with vertices $i$ and the nonbasis columns $x$, joining
$i$ to $x$ when the $i$th coordinate of $x$ is nonzero. The graph
depends only on the fundamental circuits. It is connected because
otherwise the components would use disjoint coordinate sets and
give a direct sum. Fix a spanning tree. In any field model we can
scale basis coordinates and columns along the tree to make each
tree entry one. Use the subfield $K$ generated by all the resulting
coefficients over the prime field.

There are two consequences of this normalization.
First, a projectivity over $D$ matching two such labelled
degree-one models is diagonal on the basis. Along each tree
edge its diagonal entry equals the scalar matching the corresponding
nonbasis columns in the two models, using the convention that the
image is the target times that scalar. All diagonal entries and
matching scalars are therefore a single element $c\in D^\times$.
Each target coefficient is the corresponding source coefficient
conjugated by $c$. This conjugates the generated fields as well.

Second, put $V_t=K[X_1,\ldots,X_r]_t$ and let $\ell_x$ denote
the normalized forms. For a word $P$ write $\ell_P$ for the
product of its forms with multiplicities. Suppose two right
$K$-linear maps $U,W$ on $V_t$, $t\ge1$, into a right $D$-space
each send the monomial basis to $D$-independent vectors, and
$U(\ell_P)$ is projectively equal to $W(\ell_P)$ for each
degree-$t$ word $P$. Write $U(J')=W(J')c_{J'}$ on the basis
monomials. For a fixed basis monomial $J$ of degree $t-1$,
compare the coefficients in
\[
                  U(J\ell_x)=W(J\ell_x)d_{J,x}.
\]
At every tree entry $(i,x)$ we have $c_{JX_i}=d_{J,x}$.
Thus $c_{JX_i}$ is independent of $i$. Any two basis monomials
are connected by single-letter changes. Hence there is only one
scalar $c_{J'}=c$, and all $d_{J,x}$ equal $c$. The other
entries give $c p=p c$ for every coefficient $p$ of every form.
Consequently $c$ commutes with $K$ and $U(v)=W(v)c$ on all of $V_t$.

We give the assembly argument to track the order of the scalars.
Suppose $d\ge3$ and apply induction to each slice of multiples
of a letter $a$. Two distinct slices $a,b$ share the multiples
of $ab$. Fix a basis word $P$ of degree $d-3$. The common labels
$abPx$ give a copy of $M$. In each field model the map from the
degree-one space to this copy is multiplication by a fixed
nonzero polynomial, followed by the map presenting the slice.
It has independent basis images over $D$ since independence of
vectors over a subfield is preserved upon extending scalars to
$D$. The degree-one models are therefore projectively equivalent.
The first consequence of tree normalization aligns all models
with a fixed one by conjugation. This preserves projective
equivalence on every degree since conjugating the coefficients
of a column is left multiplication by $cI$ followed by right
scaling by $c^{-1}$. We now have the same $K$ and $\ell_x$
throughout.

Let $T_a$ be the right $K$-linear map from $V_{d-1}$ presenting
slice $a$. By the second consequence on $V_{d-2}$ we have
\[
              T_a(\ell_b v)=T_b(\ell_a v)c_{ab},
\]
where $c_{ab}$ centralizes $K$ and $c_{ba}=c_{ab}^{-1}$.
On a common multiple of three distinct letters $a,b,e$ this
gives $c_{ae}=c_{be}c_{ab}$. Fix $e$ and put $c_{ee}=1$.
Replace each $T_a$ by its right multiple by $c_{ae}^{-1}$.
The new maps are right $K$-linear and satisfy
$T_a(\ell_b v)=T_b(\ell_a v)$ for all $a,b$. Hence
\[
                        T(X_iJ)=T_{b_i}(J)
\]
is well defined on the basis of $V_d$ regardless of which factor
is chosen first. Extend by right $K$-linearity. For a basis
word $J=X_iJ'$ of degree $d-1$ the identity gives
$T(\ell_a J)=T_{b_i}(\ell_a J')=T_a(J)$, and thus the same
holds on all of $V_{d-1}$. The images of the degree-$d$ basis
words form a $D$-basis of the represented power. This proves
projective equivalence on the given columns. Multiplication by
any fixed product of the nonzero forms is injective, giving
the assertion for every lower degree by restriction.
\end{proof}

\begin{corollary}[Prescribed powers of an additive table]\label{Rlatin:prescribed}
Let $G=(\ZZ/p\ZZ)^t$ with $t\ge2$, and $M=N(G)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every division-ring representation of any ordinary degree
$d\ge2$ power of $M$ is projectively equivalent to a field model of
products in characteristic $p$.
\item If a prescribed $Q_h$ occurs in witnesses of unbounded degree
and $2\le h<p^{t-1}$, that $Q_h$ and its lower powers are realized
by one field model in characteristic $p$.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply Proposition~\ref{Rlatin:canonical} and
Theorem~\ref{Rlatin:prop} to obtain (i). The characteristic is
forced already by any degree-one slice. For (ii) use the two
nets in the proof of Theorem~\ref{Rlatin:full}, with $H$ of index
$p$. The given $Q_h$ is connected, since one may change one
letter at a time within connected copies of $M$. The grid
products from Theorem~\ref{A:main} therefore give a division-ring
representation of this $Q_h$. Apply (i).
\end{proof}

For the smallest example $G=(\ZZ/2\ZZ)^2$ the interval in (ii)
is empty. The statement about a represented square still applies.
For $G=(\ZZ/3\ZZ)^2$ it gives the square itself, without a
representation hypothesis on the supplied sequence. Higher
degrees require a separate argument.

\section{Realizing an entire chain over one field}
\label{R:bridge}
The strict inequality $h<p^{t-1}$ of
Corollary~\ref{Rlatin:prescribed}(ii) reaches $h=p$ for $t\ge3$.
For $t=2$ it stops at $p-1$. To cross this gap we first force
the pure powers on each transversal to be collinear. A net
argument with repeated factors will then force a representation
of the given $p$th power, recovering the missing incidences on
the three supporting lines.
\begin{theorem}[Two generators suffice]\label{R:two}
Let $p$ be prime, $G=(\ZZ/p\ZZ)^t$ with $t\ge2$ and let $N(G)$
be the unmarked table of Section~\ref{Rlatin:chap}.
Every infinite ordinary chain on $N(G)$ is realized in every
degree by the products of a single set of linear forms over a
field finitely generated over $\FF_p$.
\end{theorem}

The power in a given degree is part of the input. In particular
the conclusion is stronger than the existence of one realizable
chain. Throughout the proof the given chain is denoted by $Q$.
We use $I_d(P)$ and $f_j(r)$ as in Section~\ref{A:first}.
A pair of words is coprime when no parallel class meets both words.

\subsection{Two coprime products}

\begin{lemma}\label{R:coprime}
In any chain on a loopless matroid of rank $r\ge2$, for two
coprime words $P,T$ of degrees $k,l\ge1$, the flats spanned by
$I_d(P),I_d(T)$ are a modular pair. Their intersection is the
flat spanned by $I_d(PT)$.
\end{lemma}
\begin{proof}
We may assume $d\ge\max(k,l)$. Put $h=d-k$ and write
$T=t_1\cdots t_l$, allowing repetitions. For $0\le j\le l$
let $L_j=I_d(Pt_1\cdots t_j)$. For $j<l$ with $j\le h$, the
rank of $L_j$ over $I_d(T)\cup L_{j+1}$ is at least its rank over
$I_d(t_1\cdots t_{j+1})$. After cancelling the first $j$ letters
of $T$, the latter conditional rank is $f_{h-j}(r-1)$ by reduction
by $t_{j+1}$. Indeed all factors of $P$ remain nonloops and
multiplication by $P$ identifies the reduced power of degree
$h-j$ with its image. Sum the inequalities, using $L_l\subseteq
I_d(T)$ and discarding the empty levels. This gives
\[
       \rk(I_d(P)\mid I_d(T))
          \ge \sum_{j=0}^{l-1} f_{h-j}(r-1)
          = f_h(r)-f_{h-l}(r).
\]
The common subset $I_d(PT)$ has rank $f_{h-l}(r)$, giving the
reverse inequality. The common flat contains its closure and has
at most this rank by submodularity. This proves both claims.
\end{proof}

\begin{lemma}[A net with powers on its transversals]\label{R:fat}
Let $(A,B,C)$ be a $(3,k)$-net in a simple matroid. Suppose that
in degree $e$ each transversal $\{a,b,c\}$ gives a triangle
$\{a^e,b^e,c^e\}$. In degree $ke$, if available, the three words
\[
        U=\prod_{a\in A}a^e,\qquad V=\prod_{b\in B}b^e,\qquad
        W=\prod_{c\in C}c^e
\]
form a triangle.
\end{lemma}
\begin{proof}
For each $a$, match $B$ to $C$ by transversals through $a$.
Replacing the matched powers one at a time gives
$W\in\cl(V\cup I_{ke}(a^e))$, where a word in a union denotes
its singleton. Indeed each replacement is licensed by the
degree-$e$ triangle multiplied by the remaining factors.
Suppose the same assertion holds for a nonempty partial product
$P$ of the blocks $a^e$. Use a new block $a'^e$.
The flats of the $P$- and $a'^e$-multiples are modular by
Lemma~\ref{R:coprime}. Their union lies in the closure of the multiples of
two single letters, one from $P$ and the other $a'$. Reduction
by those two letters leaves $V$ a nonloop, since a line containing
two distinct letters of $A$ misses $B$ by the net property.
Lemma~\ref{A:extra} now puts $W$ in the closure of $V$ and the
$Pa'^e$-multiples. Induction reaches $U$. Each pair of the
three words is independent by reduction by a letter from one of
the two disjoint classes. This proves the lemma.
\end{proof}

\subsection{The transversal calculation at the missing degree}

Fix $a=a_i,b=b_j,c=c_{i+j}$. For every order-$p$ subgroup $H$
put
\[
 A_H=\prod_{\delta\in H}a_{i+\delta},\qquad
 B_H=\prod_{\delta\in H}b_{j+\delta},\qquad
 C_H=\prod_{\delta\in H}c_{i+j+\delta}.
\]
By Lemma~\ref{R:fat} with $e=1$, each triple is a triangle.
Choose distinct order-$p$ subgroups $H,K$. They intersect only
at zero.

\begin{lemma}\label{R:twochoices}
In $Q_p$ one has $a^p\in\cl\{A_H,A_K\}$ and the corresponding
two assertions for $b,c$.
\end{lemma}
\begin{proof}
When $p=2$, cancel the common factor $a$ and use the supporting
line, on which the three remaining labels are distinct. Assume
$p>2$. The given $Q_{p-1}$ has a field model in characteristic
$p$ by Corollary~\ref{Rlatin:prescribed}, since $p-1<p^{t-1}$.
In this model the three supporting lines are concurrent, because
$G$ is noncyclic. The coordinate calculation in
Lemma~\ref{Rlatin:coords} gives representatives on the first
line of the form $X+u_i Z$, with
$u_{i+\delta}-u_i=\lambda(\delta)$ for an injective additive
map $\lambda$. Write $L=X+u_i Z$. Cancelling the letter $a$
in our three labels, the three degree-$(p-1)$ products are
represented up to nonzero scalars by
\[
 L^{p-1},\qquad L^{p-1}-\lambda(h)^{p-1}Z^{p-1},\qquad
 L^{p-1}-\lambda(k)^{p-1}Z^{p-1},
\]
where $0\ne h\in H$ and $0\ne k\in K$. This follows by taking
the product over the nonzero prime-field scalars. The two
coefficients of $Z^{p-1}$ differ, since equality would put
$\lambda(h)/\lambda(k)$ in $\FF_p^\times$ and injectivity would
give $H=K$. Thus the last two products span the first.
Multiply back by $a$ in the given chain. The same calculation
works on each of the three lines.
\end{proof}

\begin{proposition}\label{R:transp}
Every transversal gives a triangle $a^p,b^p,c^p$ in $Q_p$.
\end{proposition}
\begin{proof}
Write $S$ for the degree-$p$ monomials on $\{a,b,c\}$.
By the two triangles of products and Lemma~\ref{R:twochoices},
the four labels $A_H,B_H,A_K,B_K$ span $a^p,b^p,c^p$.
We claim that $A_H,B_H$ have rank two over $S$.

First $A_H$ is outside $\cl(S)$. In the slice of multiples of
$a$, the span of $S$ meets that slice precisely in the span of
$a$ times the degree-$(p-1)$ monomials on the transversal.
To see this, use a basis containing $a,b$. Both sets are spanned
by parts of the monomial basis and the common basis part already
attains the submodular upper bound for the intersection. After
cancelling $a$, the word $A_H/a$ has every letter off the
transversal, so it survives reduction by $\{a,b\}$. This proves
the first assertion.

Next contract all $a$-multiples. This kills $A_H$ and leaves $S$
spanned by the single nonloop $b^p$. In the reduced chain, cancel
$b$ from $B_H$ and $b^p$. All remaining factors of $B_H/b$ are
nonparallel to $b$ in $N(G)/a$, because the original transversal
meets the second supporting line only at $b$. Further reduction
by $b$ therefore distinguishes $B_H/b$ from $b^{p-1}$. Thus
$B_H$ is outside $\cl(S\cup\{A_H\})$, proving the claim.

Put $F=\cl\{A_H,B_H,A_K,B_K\}$. We have $\rk(F)\le4$
and $\rk(F\mid S)\ge2$. Submodularity gives
\[
 \rk(F\cap\cl(S))\le\rk(F)-\rk(F\mid S)\le2.
\]
All three points $a^p,b^p,c^p$ belong to this intersection. Any
two are independent by the monomial basis property.
\end{proof}

\subsection{Closing the induction}

\begin{lemma}[Rescaling the degrees]\label{Rlatin:rescale}
Suppose $(Q_j)_{j\ge1}$ is an infinite compatible sequence of
ordinary powers of a simple matroid $M$, and in $Q_b$ the
restriction to the labels $x^b$ is a copy of $M$ via $x\mapsto x^b$.
Then the matroids
\[
          Q'_j=Q_{bj}\big|\{P^b:P\in\Sym^j E(M)\}
\]
on the labels $P$ form another infinite compatible sequence on $M$.
\end{lemma}
\begin{proof}
Multiplication of labels $P$ by a fixed word $L$ becomes
multiplication by $L^b$ in the original sequence. The required
restriction isomorphisms follow at once. For a basis $I$ of $M$
the labels $P^b$ supported on $I$ are distinct members of the
degree-$bj$ monomial basis. They span the restriction by substitution
of the basis letters in one position at a time in the new alphabet,
using the stated hypothesis in degree $b$. This gives the full
rank in each rescaled degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R:two}]
Fix an order-$p$ subgroup $H<G$ and $g\notin H$. Use the two nets
\[
 (A_{g+H}, B_H, C_{g+H}),\qquad (B_H,C_H,A_H),
\]
where here subscripts denote sets in the three supporting lines.
Use the order of classes as displayed. A point of $A_{g+H}$ and
one point from each of $B_H,C_H$ are independent. This is the
transversality needed in Proposition~\ref{A:two}.

By Proposition~\ref{R:transp} and Lemma~\ref{R:fat} each net
supplies a triangle of degree $p^2$, with every letter of each
class appearing $p$ times. The two pairs of first and second
words are coprime within each pair. Apply Proposition~\ref{A:two}
with $h=p<p^2$ to obtain independent vertex blocks for
arbitrarily large square grids. The two third words give the
edge multipliers, and their simultaneous use gives the common
point at each cell, as in Lemma~\ref{A:apex}. For clarity, the
five classes used here are $A_{g+H},B_H,C_{g+H},C_H,A_H$
with $B_H$ used twice. The first edge type is recognized by a
block on $C_{g+H}$ and the second by a block on $A_H$.
The powers of the first vertex word and of the second net's
second vertex word read the two indices. Each full block has
degree $p^2>h$ and its multiplicity is the minimum of the
letter multiplicities divided by $p$ and rounded down over
that class. Hence the degree-$h$ remainder cannot obscure these
indices. All vertex and edge labels have the required distinctness.

This gives products of $Q_p$ with arbitrarily large grids.
The original matroid is connected by its lines and transversals,
and so is $Q_p$ by single-letter changes.

Consequently \cite[Theorem~A(i) and Corollary~4.2]{Sprev} give a
division-ring representation of $Q_p$.
Corollary~\ref{Rlatin:prescribed}(i) converts this into an
ordinary field model in characteristic $p$. In this model a form
$\sum_i u_i X_i$ has $p$th power $\sum_i u_i^p X_i^p$.
The Frobenius map is injective on the coefficient field and
preserves the vanishing and nonvanishing of all minors.
Accordingly the pure powers $x^p$ give a copy of $M=N(G)$,
including the three supporting lines, in $Q_p$.
Apply Lemma~\ref{Rlatin:rescale} with $b=p$. The resulting sequence
satisfies exactly the same hypotheses. Iterating, we find that
for every $q=p^j$ the pure powers $x^q$ carry a copy of $M$ in
the given $Q_q$.

Fix an arbitrary $h\ge2$ and choose $q>h$ of this form.
Select three distinct letters $a,b,c$ of the first side and three
distinct letters $u,v,w$ of the second. In $Q_q$ the two triples
\[
                (a^q,b^q,c^q),\qquad (u^q,v^q,w^q)
\]
are triangles. We spell out how to use them since factors now
repeat within a word. The two pairs of words $(a^q,b^q)$ and
$(u^q,v^q)$ are coprime within each pair and
$\rk_M\{a,u,v\}=3$. Thus Proposition~\ref{A:two} gives independent
copies of $Q_h$ at the words
\[
              a^{qi}b^{q(m-i)}u^{qj}v^{q(m-j)},
                  \qquad 0\le i,j\le m,
\]
in degree $h+2mq$. For an edge in the first direction replace
the varying block $a^q$ or $b^q$ by $c^q$, and in the second
direction replace $u^q$ or $v^q$ by $w^q$. For each degree-$h$
label the two triangle relations give the spoke triangles of
Lemma~\ref{A:apex}. Making both replacements gives the common
point in each cell. The fibres at the edges are copies of $Q_h$
by multiplication, and the spoke copies attain the full product
rank. The labels are distinct since the exponent of each letter
in the degree-$h$ factor is less than $q$. Thus deleting the
spokes gives products of $Q_h$ with arbitrarily large square
grids, as in the proof of Theorem~\ref{A:main}.

As $Q_h$ is connected, the grid test gives a division-ring
representation. Corollary~\ref{Rlatin:prescribed}(i) now realizes
this power and every earlier one by products over a field of
characteristic $p$. This works for each $h$ separately.

For completeness one can choose coordinates simultaneously
without assuming uniqueness of the representations. In the
polynomial ring over $\FF_p$ on three coordinates for every
letter of $M$, form the coefficient matrices of all products
in the three formal variables. In degree $d$ take the maximal
minors for all sets of $\binom{d+2}{2}$ columns. Let $I$ be the
ideal generated by the minors required to vanish by the given
matroids, and let $S$ be the multiplicative set generated by
the minors required to be nonzero. The ideal $I$ is disjoint
from $S$. Indeed an equality witnessing an intersection uses
only finitely many degrees and is impossible in a field model
through their maximum. The localization of the quotient by $I$
at the image of $S$ is therefore nonzero. Quotient by a maximal
ideal and take the subfield generated by the original coordinates.
All prescribed bases and nonbases in all degrees are then correct.
\end{proof}

\section{The parameters of all chains on an additive table}
\label{Rparam:chapter}

\subsection{The classification}

Fix a prime $p$, an integer $t\ge2$, and the group $G=\FF_p^t$
with its ordered basis $e_1,\ldots,e_t$. All labels of the table
$M=N(G)$ are fixed. Two chains are equal when every labelled
subset has the same rank in each degree. In particular, an
automorphism permuting the subscripts of the table is not allowed
in this comparison.

Put $R=\FF_p[Z_2,\ldots,Z_t]$. For $i=(i_1,\ldots,i_t)\in G$ put
\[
                 L_i=i_1+\sum_{j=2}^t i_j Z_j,\qquad
                 \Delta_G=\prod_{0\ne i\in G}L_i.
\]
The repetitions up to nonzero scalars in this product are harmless.
For a prime ideal $\mathfrak p$ of $R$ avoiding $\Delta_G$, let
$K(\mathfrak p)$ be the fraction field of $R/\mathfrak p$.
Write $z_j$ for the image of $Z_j$ and $\lambda(i)$ for the
image of $L_i$ in this field. Use the following list of linear
forms in $X,Y,W$.
\begin{equation}\label{Rparam:columns}
 \begin{aligned}
       a_i&=X+\lambda(i)W,\\
       b_i&=Y+\lambda(i)W,\\
       c_i&=X+Y+\lambda(i)W .
 \end{aligned}
\end{equation}
Let $\mathcal Q(\mathfrak p)$ be the labelled chain obtained by
taking all products of these forms.

\begin{theorem}[Parameter space]\label{Rparam:classification}
The assignment $\mathfrak p\mapsto\mathcal Q(\mathfrak p)$ is a
bijection from the prime ideals of $R$ avoiding every nonzero
affine linear form onto the infinite compatible chains of ordinary
symmetric powers of $M$. Moreover, for two such ideals,
\[
 \mathcal Q(\mathfrak q)\preceq\mathcal Q(\mathfrak p)
             \quad\Longleftrightarrow\quad
                         \mathfrak p\subseteq\mathfrak q ,
\]
where $\preceq$ means the weak order on every degree simultaneously.
For this comparison it suffices to check unboundedly many degrees.
\end{theorem}

Here $\mathcal Q'\preceq\mathcal Q$ means that in each degree
every independent set of $\mathcal Q'$ is independent in $\mathcal Q$.
Equivalently the ranks of all labelled subsets are no larger in
$\mathcal Q'$. We will give a test directly in the parameters of
the table. This also yields quantitative bounds on how many
degrees two different chains can have in common.
\begin{proof}[Proof of existence and the easy implication]
Avoiding $\Delta_G$ is equivalent to the injectivity of the
additive map $\lambda$. Consequently the three lines of
\eqref{Rparam:columns} carry precisely the required distinct points.
The transversal through $a_i,b_j$ meets the third line at
$c_{i+j}$, and no labelled point lies on two supporting lines.
This represents $M$ and gives the required products.

Conversely Theorem~\ref{R:two} realizes any given chain by one
field model in characteristic $p$. Lemma~\ref{Rlatin:coords}
forces concurrency in degree one. In its notation, replace
$X,Y$ by $X+Wu_0,Y+Wv_0$. The offsets now vanish on each
line, and the remaining three lists are the same additive
embedding of $G$ by the equation $w_{i+j}=u_i+v_j$.
Multiply $W$ by the nonzero value of this embedding at $e_1$
and divide all the other coefficients of $W$ by that value.
This gives \eqref{Rparam:columns} for a tuple $(z_2,\ldots,z_t)$
in the field. These changes of coordinates and scalings of the
individual forms preserve all product ranks in every degree.
Take the kernel $\mathfrak p$ of evaluation at that tuple.
It avoids $\Delta_G$ and is prime. Each entry in a product matrix
is a polynomial in the tuple with coefficients in $\FF_p$.
All minors consequently have the same vanishing pattern over
$K(\mathfrak p)$ as in the given model. This proves surjectivity.

The same determinant argument shows that if
$\mathfrak p\subseteq\mathfrak q$, every vanishing minor for
$\mathfrak p$ vanishes for $\mathfrak q$. This proves the
indicated weak order. A comparison in any higher degree restricts
to each lower degree by multiplying the labels by one fixed
power of $a_0$.
\end{proof}

\subsection{Reading polynomials from one degree}

For the converse, we construct a self-contained register machine
inside a single ordinary symmetric power, using addresses along a
serpentine path through a square array of monomials in three
variables. A path with $2L-1$ vertices fits in ordinary degree
$O(\sqrt L)$ at fixed prime and register width. The proof below is
complete and self-contained, with no logical dependence on any
unpublished companion manuscript.
A program of width $w$ starts with one free variable $u$ in its
first register and zeros elsewhere. In each step each register
receives zero, an old register, the negative of an old register,
the sum of two old registers, or the product of an old register by
a parameter $z_j$. At most one distinct parameter occurs per step.
The choice may change at the next step. The same old register can
be read repeatedly. We first write all such instructions with
formal parameters $Z_j$ and then evaluate them by $Z_j\mapsto z_j$. A specified final register is the output.

\begin{lemma}[A path of computation slices]\label{Rparam:test}
Let $F\in R$. Suppose a program of $L\ge1$ steps computes
$F(Z_2,\ldots,Z_t)u$ identically over $R$, before any
specialization. Put
\begin{align*}
 s&=\lceil\log_2(3w)\rceil+\lceil\log_2(2w)\rceil+6,
        & b&=\lceil\sqrt{2L-1}\rceil,\\
 q&=p^{s+1}, & D&=\frac{q-1}{p-1}+2(b-1)q .
\end{align*}
There are a set of word labels $C$ and another word label $y$
in degree $D$, chosen independently of $\mathfrak p$, such that
$\rk(C)$ is constant over all the chains
$\mathcal Q(\mathfrak p)$ and
\[
                    \rk(C\cup\{y\})=\rk(C)
                        \quad\Longleftrightarrow\quad
                              F\in\mathfrak p .
\]
\end{lemma}

\begin{proof}
The proof describes the actual factors of the labels, so the same
rank test works under every evaluation. Write $n=2(b-1)$ and let
$A$ be the degree-one matrix in \eqref{Rparam:columns}.

\paragraph{Separating the coordinates.}
In degree $D$ use words
\[
                       x_0 x_1^p\cdots x_s^{p^s} P^q ,
\]
where $x_0$ is arbitrary, each $x_j$ for $1\le j\le s$ is one of
$a_0,b_0,c_0$, and $P$ is a word of degree $n$. If $n=0$ the
last word is the empty product. Each exponent from the first
$s+1$ factors is less than $q$. Division by $q$ recovers the
exponents of $P$, and the base-$p$ digits of the remainders
recover the $x_j$. This works for the monomial labels and for
the monomial basis coordinates. Indeed, over a field of
characteristic $p$ the $p^j$th power of a linear form has only
pure $p^j$th powers of variables as terms, with the coefficients
raised to $p^j$. Thus no exponent carries occur below $q$.
Different choices of coordinate in each position and of the
degree-$n$ monomial in the last factor give distinct degree-$D$
monomials. The corresponding restriction therefore has matrix
\[
        A\ \otimes\ [X,Y,X+Y]^{\otimes s}\
            \otimes\ [\ell_P]_{P}^{[q]},
\]
where $\ell_P$ is the product in the last factor, the brackets
$[q]$ denote entrywise Frobenius, and the three columns of each
middle factor are written in its two-dimensional span. Zero
coordinate rows may be dropped. In the last factor we will use
only forms with prime-field coefficients.

\paragraph{Simultaneous access to the parameters.}
Contract the columns with $x_0=b_0$ and a basis in the remaining
factors. This implements the quotient by $Y$ in the first factor.
In that quotient keep the ordered labels
\[
        a_0,\ b_{e_1},\ a_{e_1},\ a_{e_2},\ldots,a_{e_t}.
\]
They have the following single matrix, common to all the slices,
\[
                [X,\ W,\ X+W,\ X+z_2W,\ldots,X+z_tW].
\]
The first three labels provide the same basis and the same
copy operation throughout. Multiplication by $z_j$ uses the
fourth label of the ordered sublist
$(a_0,b_{e_1},a_{e_1},a_{e_j})$. Thus the procedure uses one
untwisted copy of $A$, even for polynomials in many variables.
In particular there is no choice of unrelated coordinates for
different parameters.

\paragraph{The address path.}
For the last factor use the basis
\[
             E_1=-X,\qquad E_2=-Y,\qquad E_3=X+Y+W .
\]
Up to column scalings the three labels are $a_0,b_0,c_{e_1}$.
Moreover $E_3+E_1=b_{e_1}$ and $E_3+E_2=a_{e_1}$. Use the
$b^2$ basis monomials
\[
               H_{ij}=E_1^i E_2^j E_3^{n-i-j},
                           \qquad 0\le i,j<b.
\]
They have nonnegative exponents and are linearly independent.
For horizontally adjacent entries, their sum is
\[
             H_{ij}+H_{i+1,j}
              = E_1^i E_2^j E_3^{n-i-j-1}(E_3+E_1).
\]
There is an identical formula in the other direction using
$E_3+E_2$. Each sum is therefore an actual labelled column
up to scaling. The sign choices cause no problems in characteristic
two. Traverse the rows of the square, reversing direction on
successive rows, and retain the first $2L-1$ vertices of that
path and the sum columns between consecutive vertices. Use this
choice of the last factor throughout, including when selecting
a basis for the contraction of $b_0$ above. In path coordinates
the retained columns are the units $h_i$ and the adjacent sums
$h_i+h_{i+1}$. All of their labels were specified using only
$e_1$ and the zero subscript.

\paragraph{The equations at a step.}
Each unit $h_i$ gives a separate copy of the first factor after
the quotient, tensored with $s$ triangle factors. Index this
copy by $(v,j)$ with $v\in\{0,1\}^s$ and $j\in\{0,1\}$,
where $j$ selects $X$ or $W$. Let $u_{i,v,j}$ be the corresponding
basis column. Before performing any further contractions, write
the signed coordinates of a linear functional as
\[
               Y_{i,v,j}=(-1)^{i+|v|+j}\varphi(u_{i,v,j}).
\]
Contracting columns imposes the equations that $\varphi$ vanishes
on those columns. In the quotient the values of $\varphi$ on a
retained list of labels, as linear forms on the solution space,
represent the corresponding minor. We use the following elementary
column choices.
\begin{itemize}
\item A unit sets its own variable to zero. A sum of neighboring
units, from one of the triangle factors or the column $X+W$,
equates the signed variables.
\item The column $X+z_k W$ sets the value at $j=0$ to $z_k$
times the value at $j=1$, keeping the other indices fixed.
\item On a two-dimensional face in the $v$ coordinates the sum of
all four units is a column, using the sum in each of those triangle
factors. It imposes $Y_{00}+Y_{11}=Y_{01}+Y_{10}$ on the four
corners, with the other indices suppressed. Setting $Y_{11}=0$
adds the two off-diagonal inputs at $00$. Setting both $Y_{11}$
and $Y_{00}$ to zero gives a negation between them.
\end{itemize}

\paragraph{The register positions.}
Use odd $i$ for program steps and even $i$ for transfers. In a
step, partition the $s$ bits of $v$ into five groups.
\[
\begin{array}{@{}lr@{}}
\toprule
\text{Role}&\text{Number of bits}\\
\midrule
w\text{ updates and two banks of }w\text{ terminals}
   &\lceil\log_2(3w)\rceil\\
w\text{ old and }w\text{ new register indices}
   &\lceil\log_2(2w)\rceil\\
\text{Two-dimensional faces for arithmetic}&2\\
\text{Three separate flags}&3\\
\text{One switch}&1\\
\bottomrule
\end{array}
\]
Within each of the $w$ update positions place the required
operation. Use a face with $j=0$ for addition or negation, an edge
in the $j$ direction for a copy or a parameter multiplication,
and a zeroed unit for the constant zero. For an edge or single
unit set both face bits to zero. Take the input and output
corners of the operation as ports, at most three in all. The
zero update has one output port fixed to zero. Use a single port
at $j=0$ with both face bits zero at every terminal position.
All ports start with the index, flags and switch zero.

Each port belongs to one of the $2w$ register indices. For
example, the ports for two occurrences of the same old register
have the same index, even in the sum of that register with itself.
At each update or terminal position assign distinct flags to
its ports. Starting from a port, raise its flag, write its register
index by changing one bit at a time, then raise the switch.
Contract the equality columns along this path. Up to the switch,
the paths are separated by position and flag, and avoid every other
arithmetic corner. With switch one and register index fixed, the
remaining coordinates give a connected cube. Join the arrivals in
this cube by a tree of equality edges. The $j$ direction uses
$X+W$. Distinct register indices use disjoint cubes. Set all unused
variables to zero by contracting their units. There is now exactly
one variable per register index. The new registers are determined
by the old ones, and no condition has been placed on the latter.

\paragraph{Transfers.}
Alternate the roles of the two terminal banks at consecutive
steps. The exiting terminal in one step and the entering terminal
in the next step then have identical local coordinates. In the
intermediate even slice keep just the variables with those $w$
local coordinates. Set all others to zero. The two consecutive
path sums tensored with $X$ and the corresponding cube units
equate the exiting and entering signed values. Changing the
parameter from one step to the next does not affect this operation.

\paragraph{The terminal rank.}

After killing all but the one free input, exactly one degree of
freedom remains. Indeed, internal positions on the equality
routes are fixed by their register values, other unused positions
are killed, and each step and transfer is deterministic. Before
these equations the quotient space has dimension
$2^{s+1}(2L-1)$. Thus the rank of the columns imposing the
equations in the quotient is $2^{s+1}(2L-1)-1$, independent
of all parameters. The initial rank contracted for $b_0$ was
$2^s(2L-1)$. Take their union for $C$ and the unused terminal
of the output for $y$. The value at that terminal is
$\pm F(z_2,\ldots,z_t)u$. It vanishes identically exactly when
the output lies in the span of the contracted columns.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{Rparam:classification}]
For each polynomial $F\in R$ a width-three program suffices.
Retain $u$, an accumulator and a temporary register. For each
monomial start the temporary register at $u$ and multiply it
successively by the specified parameters with repetitions.
Add the result to the accumulator the prescribed number of
times, using representatives $0,\ldots,p-1$ for the coefficients.
The accumulator then gives the desired output. A zero polynomial
can use a single zero update.

If $\mathcal Q(\mathfrak q)\preceq\mathcal Q(\mathfrak p)$ and
$F\in\mathfrak p$, apply Lemma~\ref{Rparam:test}. The contracted
set has equal ranks, so the rank equality for the last label
persists in $\mathcal Q(\mathfrak q)$. Thus $F\in\mathfrak q$.
This proves the converse and hence injectivity.
\end{proof}

\subsection{Which chains can be recognized from a finite prefix?}

Give the set of labelled chains the topology in which one specifies
a finite prefix to obtain a basic open set. All sets of possible
rank tables in a single degree are finite and discrete. On the
prime spectrum of $R[1/\Delta_G]$ use the constructible topology,
generated by requiring a polynomial either to vanish or to be
nonzero. Write
\[
      \delta(\mathfrak p)=
      \operatorname{trdeg}_{\FF_p} K(\mathfrak p).
\]

\begin{theorem}[Limits of finite-field chains]\label{Rparam:topology}
The bijection of Theorem~\ref{Rparam:classification} is a
homeomorphism for these topologies. The space is countably infinite.
A chain is determined among infinite chains by one finite prefix
exactly when it is realizable over a finite field. Such chains
are dense.

More precisely, start with all chains and repeatedly remove the
isolated points of the remaining space. After $j$ rounds the
remaining chains are exactly those with $\delta(\mathfrak p)\ge j$.
After $t-1$ rounds only the chain of the zero ideal remains.
\end{theorem}
\begin{proof}
The ranks in any prescribed finite prefix are determined by
finitely many polynomial minors of \eqref{Rparam:columns} and
their product matrices. Conversely, Lemma~\ref{Rparam:test}
reads any polynomial vanishing condition from a finite degree.
This proves the assertion about the topologies. The ring is
countable and Noetherian, so there are at most countably many
ideals. A prime with $\delta=0$ gives a finitely generated
algebraic field extension of $\FF_p$, hence a finite field.
Conversely any finite-field realization gives such a prime by
the normalization in Theorem~\ref{Rparam:classification} and
injectivity.

We give the details of the successive removals. Write $S$ for
$R[1/\Delta_G]$ and identify its primes with the primes under
consideration. We use Noether normalization and lying over for
integral extensions. If a finitely generated domain $B$ over
$\FF_p$ has fraction field of transcendence degree $d$, it is
finite integral over a polynomial subring in $d$ variables.
Every nonzero prime of $B$ contracts to a nonzero prime in
this subring. Indeed localizing at the nonzero elements of the
subring gives a finite-dimensional domain over a field, hence
a field, and the localization of $B$ is injective. Thus passing
to a proper prime quotient by a nonzero prime strictly decreases
the transcendence degree.

For a prime $\mathfrak p$ with $\delta(\mathfrak p)=j$, impose
the vanishing of finitely many generators of $\mathfrak p S$.
The only prime satisfying these equations and having transcendence
degree at least $j$ is $\mathfrak p S$ itself. This isolates the
point in that subspace.

Now take a prime with $\delta(\mathfrak p)=d>j$. Any given basic
neighborhood consists of finitely many equations in the prime
and inequations with product $f$ outside the prime. Apply
normalization to the domain $B=(S/\mathfrak p S)[1/f]$.
It is finite integral over $\FF_p[T_1,\ldots,T_d]$.
For each monic irreducible $g$ in $\FF_p[T_1]$ take a prime
lying over $(g)$. The resulting quotient has transcendence
degree $d-1$, by integrality over the polynomial subring modulo
$(g)$. These infinitely many distinct primes correspond to
distinct points of the prescribed neighborhood with
$\delta=d-1\ge j$. Thus the original point is not isolated in
that subspace. This proves the removal assertion by induction.
Starting with the zero ideal also proves infinitude, and repeating
the construction inside any given basic neighborhood reaches
$\delta=0$, proving density.
\end{proof}

For a field $K$ let $\Rep(K)$ be the class of all finite matroids
representable over $K$.
\begin{corollary}\label{Rparam:minor}
For the chain at $\mathfrak p$ the union of the minor classes of
its members is exactly $\Rep(K(\mathfrak p))$.
\end{corollary}
\begin{proof}
Every power and hence each minor is representable over
$K(\mathfrak p)$. For the converse, take a finite matrix over this
field. Clear the denominators within each column separately. The
resulting columns have entries that are polynomials in
$z_2,\ldots,z_t$, and represent the same matroid.

The construction of Lemma~\ref{Rparam:test} works with any number
$r$ of free input registers and any number of output registers,
by choosing the width accordingly. Keep the inputs $u_1,\ldots,u_r$.
For each column $(f_i)_i$ of the cleared matrix, reserve a separate
output register starting at zero. For each monomial of $f_i$, copy
$u_i$ to a temporary register, multiply by the parameters one at a
time and add to this output the required number of times modulo $p$.
Copy all registers not being updated at a step. The contraction
equations thus leave a solution space with the $r$ free coordinates
$u_i$. The values on the reserved terminal units are the linear forms
$\sum_i f_i u_i$, up to signs. Restriction to these units gives the
desired matrix up to column scaling. Zero columns and proportional
columns are allowed, since distinct terminals carry distinct labels.
An unused free input may be added if the prescribed rank is zero.
\end{proof}

\subsection{When degree two already determines the chain}

There is a sharp special case of Theorem~\ref{Rparam:topology}
in which no register construction is needed. The smallest field
in which an additive group of dimension $t$ can embed is
$\FF_{p^t}$. In exactly this size, the group labels already
represent every field element. A rank test on four quadratic
columns then reads the whole field multiplication.

\begin{proposition}[A four-column test]\label{field:small}
For $G=\FF_p^t$, $t\ge2$, fix the label $e=e_1$. In every infinite
chain on $N(G)$ one has
\begin{equation}\label{field:criterion}
 \rk_{Q_2}\{a_0b_0,\ a_0b_e,\ a_ea_w,\ a_ua_v\}\le3
 \quad\Longleftrightarrow\quad
                   \lambda(u)\lambda(v)=\lambda(w)
\end{equation}
for all $u,v,w\in G$, where $\lambda$ is any normalized model
from \eqref{Rparam:columns}. The chain is realizable over
$\FF_{p^t}$ if and only if for each $u,v$ some $w$ passes the test.
In that case its labelled degree-two matroid determines the entire
chain. The number of such chains is
\[
                 \frac1t\prod_{j=1}^{t-1}(p^t-p^j).
\]
\end{proposition}

\begin{proof}
The first two columns are $XY$ and $XY+XW$. Modulo their span the
last two columns are
\[
             X^2+\lambda(w)W^2,\qquad
             X^2+\lambda(u)\lambda(v)W^2.
\]
This proves \eqref{field:criterion} even in characteristic two,
and also covers the case where two labels coincide. Existence of
$w$ for every pair says precisely that the finite additive subgroup
$\lambda(G)$ containing $1$ is closed under multiplication.
It is then a field, since multiplication by any of its nonzero
elements is an injection of this finite set into itself. Conversely,
an additive injection into $\FF_{p^t}$ is onto.

The table of products read by \eqref{field:criterion} is unique
because $\lambda$ is injective. For any other chain with the same
square, its normalized map $\lambda'$ identifies the same table.
Hence $\lambda'\lambda^{-1}$ is an isomorphism of the two image
fields. It preserves the ranks of every product matrix, so the
chains agree. In a fixed field of order $p^t$ the number of ordered
bases extending $1$ is the displayed product before division by
$t$. Two choices give the same labelled chain precisely when they
are related by a field automorphism, by the same multiplication
argument. The $t$ powers of Frobenius act freely on these bases.
\end{proof}

\begin{example}
For $p=t=2$ there is just one chain over $\FF_4$. The single
query with $u=e_2$, $v=e_1+e_2$ and $w=e_1$ tests
$z_2(z_2+1)=1$. Its success forces $z_2$ to have minimal polynomial
$Z^2+Z+1$, and therefore singles out that chain among all infinite
chains. Degree one cannot distinguish any of them.
\end{example}

\subsection{Two generators and the first distinguishing degree}

For $t=2$ put $Z=Z_2$. The zero ideal gives a single generic
chain, denoted by $\mathcal Q_*$, with $Z$ transcendental.
All other chains are indexed by monic irreducibles $f\in\FF_p[Z]$
of degrees $d\ge2$, since all linear polynomials with a root in
$\FF_p$ are forbidden. Denote these chains by $\mathcal Q_f$.
Each one is realized over $\FF_{p^d}$ and this is its smallest
finite field of definition up to field isomorphism. Indeed the
normalized parameter in any realization must have minimal
polynomial $f$ by Theorem~\ref{Rparam:classification}.

There are
\[
                 \frac1d\sum_{e\mid d}\mu(d/e)p^e
\]
such chains of degree $d$, where $\mu$ is the number-theoretic
M\"obius function. This follows by counting the elements of
$\FF_{p^d}$ according to their degrees over $\FF_p$ and inverting
the divisor sum. Distinct finite-field chains are incomparable
in the simultaneous weak order. All lie strictly below
$\mathcal Q_*$. In particular no finite prefix singles out
$\mathcal Q_*$.

For any other chain $\mathcal Q'$ let $\nu(f,\mathcal Q')$ be the
least positive degree at which its labelled rank table differs
from that of $\mathcal Q_f$. Put $\nu(f)=\nu(f,\mathcal Q_*)$.

\begin{theorem}[Bounds on separation]\label{Rparam:bounds}
Let $f$ have degree $d\ge2$. Put
\[
        B_p(d)=\left\lceil\sqrt{2p(d+1)-1}\right\rceil,\qquad
        U_p(d)=\frac{p^{12}-1}{p-1}+2p^{12}(B_p(d)-1).
\]
Then
\[
       \min\left\{h\ge1:\binom{h+2}{3}\ge d\right\}
          \ \le\ \nu(f)\ \le\ U_p(d).
\]
In fact the degree $U_p(d)$ distinguishes $\mathcal Q_f$
from every other infinite chain. If $f,g$ are distinct
irreducibles of degrees $d,e\ge2$, respectively, the same
lower and upper bounds hold for $\nu(f,\mathcal Q_g)$ with
$d$ replaced by $\min(d,e)$.
\end{theorem}
\begin{proof}
In the degree-$h$ product matrix a row indexed by
$X^iY^jW^k$ has entries of degree at most $k$ in $Z$. Each
factor contributing a parameter to the coefficient contributes
a factor of $W$. Thus every determinant of a square submatrix
has degree at most
\[
                     \sum_{k=0}^h k(h-k+1)=\binom{h+2}{3}.
\]
Whenever this is less than $d$, a nonzero determinant polynomial
stays nonzero modulo $f$. The rank table consequently agrees
with the generic one. This proves both lower bounds.

For the upper bound evaluate $f(Z)u$ by Horner's rule with two
registers. The first keeps the source $u$. Starting with zero
in the second, multiply it by $Z$ and then add $u$ between
zero and $p-1$ times for each successive coefficient, beginning
with the leading one. There are at most $p(d+1)$ steps. Pad with
copies to that length. Lemma~\ref{Rparam:test} gives $s=11$
and $D=U_p(d)$. In its rank test the terminal lies in the
prescribed span precisely at the prime $(f)$, since $(f)$ is
maximal. Using the smaller of the two degrees gives the final
assertion.
\end{proof}

The bound on the right is $O_p(\sqrt d)$. Its constant comes
from a general register construction and is deliberately left
visible. A counting argument improves the lower bound for most
irreducibles. All logarithms in that argument are natural.

\begin{proposition}[A lower bound for most chains]\label{Rparam:typical}
For fixed $p$ there exists $c_p>0$ such that the proportion of
monic irreducibles $f$ of degree $d$ with
\[
                  \nu(f)\ \le\ c_p\sqrt{d/\log d}
\]
tends to zero as $d$ tends to infinity. In particular the maximum
first distinguishing degree over irreducibles of degree $d$ is
$d^{1/2+o(1)}$ for fixed $p$.
\end{proposition}
\begin{proof}
There are $3p^2$ original letters. In degree $h$ the number of
columns and the full rank are respectively
\[
                   N_h=\binom{h+3p^2-1}{3p^2-1},
             \qquad r_h=\binom{h+2}{2}.
\]
If a chain differs from the generic one by degree $h$, it differs
in degree $h$ itself by restriction. Both matroids have rank
$r_h$, and the specialized bases are a subset of the generic
ones. Thus some nonzero maximal determinant vanishes modulo
$f$. There are at most $N_h^{r_h}$ determinants to consider.
Each nonzero one has at most $\binom{h+2}{3}/d$ irreducible
factors of degree $d$. Hence the number of exceptional $f$ is
at most
\[
                        N_h^{r_h}\binom{h+2}{3}/d .
\]
Its logarithm, when the count is positive and $h\ge2$, is
bounded above by $C_p h^2\log h$ for some constant $C_p$.
The total number of irreducibles is $(1+o(1))p^d/d$ by the
divisor sum above. Choose $c_p>0$ with
$C_p c_p^2<\tfrac12\log p$ and take
$h=\lfloor c_p\sqrt{d/\log d}\rfloor$. The ratio of the two
counts tends to zero. The upper bound of
Theorem~\ref{Rparam:bounds} now gives the asserted exponent.
\end{proof}

The two estimates have different quantifiers. The determinant
degree bound applies to every parameter. The counting argument
allows a small exceptional set and does not determine the exact
first distinguishing degree of any individual polynomial.

\section{Further questions}
\label{questions}

Our results resolve the all-degree existence problem for Latin square
matroids and classify all infinite chains on the noncyclic elementary
abelian tables. Several sharp finite thresholds and the general
representability frontier remain open.

The finite threshold in Theorem~\ref{B:cyclic} is sufficient for
the marked problem, but its optimality is open in particular for
the following family.
\begin{question}\label{B:odd}
For an odd prime $p$, does the rank-three Dowling geometry
$Q_3((\FF_p^2,+))$ admit an ordinary symmetric square?
\end{question}
The subsquare test of Theorem~\ref{B:subsquare} rules out degree $p$,
but even for $p=3$ that bound alone cannot rule out a square.

\begin{question}\label{B:novertex}
For the unmarked table of an abelian group with two distinct
subgroups of order $p$, does a degree-$p$ witness already force
exponent $p$?
\end{question}
Theorem~\ref{B:unmarked} proves this for $p=2$. A test for the odd
case is the degree-three question on $\ZZ/3\ZZ\times\ZZ/9\ZZ$, where
Theorem~\ref{Rlatin:full} already rules out all-degree existence but
leaves the sharp finite degree open.

\begin{question}\label{Q:cyclic}
For a cyclic group of order $n$, which prescribed infinite chains
on its unmarked table are realized by a common list of linear
forms over a field?
\end{question}
The proof for noncyclic elementary abelian groups uses the
concurrence of every representation even over a division ring.
The cyclic case has the multiplicative models of
\eqref{B:mul}, and cyclic groups of prime order also have an
additive model. Because the completion argument of
Lemma~\ref{Rlatin:complete} uses the forced incidence of the missing
point, an analogue for cyclic tables would have to accommodate the
multiplicative models.

Finally, the central open problem suggested by
Theorems~\ref{B:cyclic}, \ref{Rlatin:full}, and~\ref{R:two} extends
beyond Latin square matroids altogether.
\begin{question}\label{Q:general}
Does an arbitrary finite matroid that admits ordinary full-rank
symmetric powers in every positive degree necessarily admit a
representation over a field? More strongly, for which representable
matroids does every infinite compatible chain of ordinary symmetric
powers arise in all degrees from a single list of linear forms over
a field?
\end{question}
For iterated symmetric squares, \cite[Theorem~D]{Sprev} answers the
first question affirmatively for all finite matroids; for ordinary
powers, the question is directly motivated by Anderson's work on
tropical ideals \cite[Theorem~1.4 and Remark~3.18]{Anderson}.
Ordinary symmetric powers carry far less external data than iterated
squares, yet for every Latin square matroid---marked or
unmarked---they already force field representability, and on
noncyclic elementary abelian tables every infinite compatible chain
rigidifies to a prime ideal over the prime field. Determining whether
all-degree ordinary symmetric powers force field representability for
general matroids remains open.

\section*{Provenance and use of AI}
OpenAI Codex (GPT-6.3) contributed to the discovery of the constructions,
drafted the text and proofs, searched the literature and wrote
the verification programs. There has been no independent human
peer review. Run \texttt{python3 anc/run.py} in the extracted source
directory to reproduce the finite checks. Their scope is limited
to the examples and certificates tested.

\end{document}